\documentclass[11pt]{amsart}
\usepackage[hyphens]{url}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage[hypertexnames=false]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{question}[theorem]{Question}

\newcommand{\R}{\mathbb R}
\newcommand{\Odd}{\mathrm{Odd}}
\newcommand{\Even}{\mathrm{Even}}
\newcommand{\even}{\mathrm{even}}
\newcommand{\cC}{\mathcal C}
\newcommand{\cS}{\mathcal S}
\newcommand{\cG}{\mathcal G}
\newcommand{\cL}{\mathcal L}
\newcommand{\cU}{\mathcal U}
\newcommand{\TD}{\Theta_D}
\newcommand{\bd}{\partial}
\DeclareMathOperator{\sign}{sign}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\lk}{lk}
\DeclareMathOperator{\cov}{cov}
\DeclareMathOperator{\defect}{def}

\newcommand{\orcidid}{0009-0000-5554-3174}

\title[Degree bounds by edge degrees]{Degree bounds for vertex maps of simplicial $4$-polytopes\\ in terms of edge degrees}
\author{Laughing Bear}
\address{Independent researcher. ORCID: \href{https://orcid.org/\orcidid}{\orcidid}}
\date{December 26, 2026}

\begin{document}
\emergencystretch=2em

\begin{abstract}
Send every vertex of a simplicial $4$-polytope $P$ with $V$ vertices to a vector of $\R^4$ and extend linearly over the boundary complex.
If the image misses the origin, the map has a degree $d$; for $n=4$ this is the topological degree in a question of F.~Bihan on systems of polynomial equations.
We prove
\[
12\,|d|\ \le\ 2V^2-7V-M ,
\]
where $M$ is the number of pairs of vertices that are not joined by an edge.
So the largest possible $|d|$ is at most $(\frac16+o(1))V^2$; the best general constant we knew before was $\frac3{16}$, and cyclic polytopes show that the constant is at least $\frac18$.
More precisely, we bound $|d|$ in terms of $V$, $M$ and the numbers of edges that lie in exactly $3$, exactly $4$, exactly $6$, or an odd number of facets.
A family of polytopes with constant $\frac16$ would need almost all edges, at least about $V^2/6$ edges in exactly three facets, at least about $V^2/3$ edges in an odd number of facets, and almost no edges in four or in six facets.
We construct triangulated $3$-spheres that have the first three properties at once; so an argument that excludes such families must use more than that the boundary is a triangulated $3$-sphere.
If every two vertices are joined by an edge, the constant is strictly below $\frac16$: then $|d|\le(\frac16-3.11\cdot10^{-5})V^2$. The proof of this part is computer-assisted; we print an outline, and the full proof is public.
We also show that the constant would be $\frac18$ for all simplicial $4$-polytopes if they had only $o(V^2)$ pairwise edge-disjoint triangular faces, which is open.
For totally sewn polytopes, a class that contains the cyclic ones, we prove $|d|\le V^2/8+42V^{5/3}$, and the constant $\frac18$ is best possible there.
The proofs were found, written and checked by AI. The bounds in terms of $V$, $M$ and the numbers of edges in three, four or an odd number of facets, the bound for polytopes with all edges, and a part of the rest are machine-checked in Lean for polytopes and maps in general position. No human has checked the proofs.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The question}
Let $F\colon\R^n_{>0}\to\R^n$ be a system of $n$ real polynomials (real exponents are allowed) with $N=n+k+1$ monomials in total.
Bihan \cite{D,B} showed that, when all maximal minors of the exponent matrix (with a row of ones) and of the coefficient matrix are nonzero, $F$ has a well-defined topological degree, and that this is the degree of a piecewise linear map on the boundary of the Newton polytope: every vertex is sent to its column of coefficients.
He proved that $|\deg F|$ is smaller than half the largest possible number of facets \cite[Theorem~2]{B}, and wrote that the maximum is not known to him for $n,k\ge3$.
In the first paper \cite{P1} we settled $n=3$. For $n=4$ we proved there
\begin{equation}\tag{$*$}\label{eq:old}
\tfrac18(N-1)(N-3)\ \le\ \max|\deg F|\ <\ \tfrac1{16}(3N^2-11N)\qquad(N\text{ odd}).
\end{equation}
The second paper \cite{P2} treats the cyclic polytopes, for which the constant is exactly $\frac18$.
Here we treat all simplicial $4$-polytopes.

Let $c^*$ be the upper limit, for $V\to\infty$, of the largest $|d|/V^2$ over all simplicial $4$-polytopes $P$ with $V$ vertices and all vertex maps of $P$ (Section~\ref{sec:setting}). Then \eqref{eq:old} says $\frac18\le c^*\le\frac3{16}$. The question whether $c^*=\frac18$ stays open, and so does the question whether $c^*<\frac16$.

\subsection{Results}
Let $P$ be a simplicial $4$-polytope with $V$ vertices, and let $M$ be the number of pairs of vertices that are not joined by an edge (the \emph{missing edges}).
The \emph{degree} of an edge is the number of facets that contain it.
Let $E_3$, $E_4$, $E_6$ be the numbers of edges of degree $3$, $4$, $6$, and $\Odd$ the number of edges of odd degree.

\begin{theorem}\label{thm:main}
For every simplicial $4$-polytope $P$ with $V\ge7$ vertices and every vertex map of $P$ of degree $d$:
\begin{align}
12|d|&\le 2V^2-7V-M,\tag{1}\label{b1}\\
64|d|&\le 9V^2-39V+18M+10E_3,\tag{2}\label{b2}\\
64|d|&\le 9V^2-39V+18M+5\,\Odd,\tag{3}\label{b3}\\
32|d|&\le 5V^2-19V-4M+\Odd,\tag{4}\label{b4}\\
144|d|&\le 24V^2-84V-12M-5E_4,\tag{5}\label{b5}\\
192|d|&\le 32V^2-112V+14M-10E_4.\tag{6}\label{b6}
\end{align}
\end{theorem}

The theorem also holds for $V=5$ and $V=6$ (Proposition~\ref{prop:small}).
Dropping $M$ from \eqref{b1} gives the constant $\frac16$.

\begin{theorem}\label{thm:sixth}
For every simplicial $4$-polytope with $V\ge5$ vertices and every vertex map, $12|d|\le2V^2-7V$. Hence $\frac18\le c^*\le\frac16$.
For Bihan's question with $n=4$ this gives $12\max|\deg F|\le 2N^2-7N$ for every $N\ge5$ (and, by his duality \cite[Theorem~3]{B}, the same for $n=N-5\ge1$, $k=4$).
\end{theorem}

\begin{corollary}[bounds without $M$]\label{cor:noM}
For $V\ge7$,
\begin{align}
56|d|&\le 9V^2-33V+2E_3,\tag{7}\label{b7}\\
416|d|&\le 63V^2-249V+19\,\Odd,\tag{8}\label{b8}\\
432|d|&\le 72V^2-252V-19E_4.\tag{9}\label{b9}
\end{align}
\end{corollary}

\begin{theorem}\label{thm:six}
For every simplicial $4$-polytope with $V\ge7$ vertices and every vertex map:
\begin{align}
192|d|&\le 32V^2-112V+29M-10E_4-5E_6,\tag{10}\label{b10}\\
1296|d|&\le 216V^2-756V-53E_4-12E_6.\tag{11}\label{b11}
\end{align}
If all edges are present $(M=0)$, then \eqref{b10} reads
\begin{equation}
192|d|\le 32V^2-112V-10E_4-5E_6 .\tag{12}\label{b12}
\end{equation}
\end{theorem}

\setcounter{equation}{12}

So the constant $\frac16$ could be reached only by a family of polytopes with very special numbers of edges (Corollary~\ref{cor:near}).
We do not know whether such a family exists. If it does, all but finitely many of its polytopes miss some edges:

\begin{theorem}[computer-assisted; outline in Section~\ref{sec:below}, full proof in \cite{Rep}]\label{thm:below}
Let $P$ be a simplicial $4$-polytope with $V\ge5$ vertices in which every two vertices are joined by an edge. Then for every vertex map
\[
|d|\le\Bigl(\frac16-3.11\cdot10^{-5}\Bigr)V^2 .
\]
\end{theorem}

The gain is small, and only for $V>18{,}702$ is the theorem stronger than \eqref{b1}. It extends to polytopes whose missing edges can all be met by at most $10^{-5}V$ vertices (Corollary~\ref{cor:few}), but not to all simplicial $4$-polytopes; for these the best constant we know is still $\frac16$. In the other direction:

\begin{theorem}\label{thm:spheres}
Let $n_0\ge5$, $t\ge1$, $V=5^tn_0$. There is a triangulated $3$-sphere with $V$ vertices in which
exactly $(V-n_0)/2$ pairs of vertices are not joined by an edge,
\[
E_3=\frac{V^2}6\,(1-25^{-t})+O(V),\qquad \Odd=\frac{V^2}3\,(1-25^{-t})+O(V),
\]
with absolute constants in $O(V)$.
\end{theorem}

We do not claim that these spheres are boundaries of convex polytopes, and we claim no vertex map of large degree on them.
The first part of the construction is due to Nevo, Santos and Wilson \cite{NSW}.

For one class of polytopes we get the constant $\frac18$.
A $4$-polytope is \emph{totally sewn} if it arises from the simplex by Shemer's sewing construction \cite{She} (Section~\ref{sec:sewn}); cyclic polytopes and Padrol's Gale-sewn polytopes \cite{Pad} belong to this class.

\begin{theorem}\label{thm:sewnmain}
For every totally sewn $4$-polytope with $V$ vertices and every vertex map, $|d|\le V^2/8+42V^{5/3}$.
The constant $\frac18$ is best possible in this class.
\end{theorem}

Finally, Section~\ref{sec:cond} gives a condition under which $c^*=\frac18$ holds for all simplicial $4$-polytopes: it is enough that the number of pairwise edge-disjoint triangular faces of a simplicial $4$-polytope with $n$ vertices is always $o(n^2)$. This is open. And Section~\ref{sec:identities} collects exact identities for the degree.

\subsection{The idea of the proof}
Take one vertex $v$ away. The convex hull of the other vertices has some facets that were not facets of $P$; they fill the hole that $v$ leaves.
How often the picture around $v$ wraps can be counted on these new tetrahedra.
Seen from the image of $v$, each new tetrahedron has between $0$ and $4$ positive triangles, and it counts $+1$ only if all four are positive.
But every triangle inside the hole is positive from exactly one of its two sides.
So there cannot be too many tetrahedra with four positive triangles.
Adding this up over all vertices gives the constant $\frac16$, and a closer look at the edges gives the terms with $E_3$, $E_4$, $E_6$ and $\Odd$.

\subsection{How the results were obtained}\label{sec:how}
The statements and proofs of this paper were found and written by the AI system Claude (Anthropic), in many separate sessions. The author directed the work and decided what to publish.
Every proof was read by at least one further session of the same AI system, which had not found it, and which derived it again; Appendix~\ref{app:prov} says who read what.
For Theorem~\ref{thm:below} this refers to the full text in \cite{Rep}, not to the outline printed here; the theorem has also been checked in Lean~4 (Section~\ref{sec:below}).
The bounds of Theorem~\ref{thm:main} and Corollary~\ref{cor:noM} were also checked in Lean, under the conditions stated in Section~\ref{sec:lean}.
No human has checked the proofs.

\subsection{Related work}
For a polytope with all edges present the hole at a vertex has no inner edges, so every vertex link is a stacked sphere.
This is due to Perles (unpublished; see Altshuler and Steinberg \cite{AS73}, Bagchi and Datta \cite{BD}, who treat all odd-dimensional spheres of this kind, and Novik and Zheng \cite[Lemma~4.1 and Remark~4.5]{NZ}, who also treat one missing edge).
Bihan's proof of \cite[Theorem~2]{B} gives $|d|<F/2$ with $F$ the number of facets, which for $n=4$ is about $V^2/4$.
The counting relations that connect the degree with the degrees of the vertex and edge links are not ours.
A vertex map is a complete simplicial multi-fan in the sense of Hattori and Masuda, and the relations are in their paper \cite[Lemma~3.1 with equation (3.1), and Corollary~3.2]{HM}; we say so at each place where we use them.
For complete fans they are the classical relations between the $h$-numbers and the numbers of faces.
We found their paper only after our proofs were written. The hole at a vertex, the inequalities and the constants are not in it.
A different use of winding numbers is due to Lee \cite{Lee}: for a simplicial polytope he writes the differences $h_k-h_{k-1}$ as winding numbers in the Gale diagram. (We know this paper only from a review and from later texts that quote it.)
For simplicial maps to the boundary of a simplex the smallest numbers of vertices and facets for a given degree have been studied, for example in \cite{AM,Rya,BGT}.
In a search of arXiv, OpenAlex and the web (December 2026) we found no earlier bound with the constant $\frac16$ for all simplicial $4$-polytopes, and no bound for such degrees in terms of edge degrees.
MathSciNet and zbMATH were not searched.

\section{Setting}\label{sec:setting}

$P$ is a convex polytope in $\R^4$ whose facets are tetrahedra, $V$ is its number of vertices, and $K$ is its boundary complex, oriented as a $3$-sphere.
$E$ and $F$ are the numbers of edges and of tetrahedra of $K$, and $M=V(V-1)/2-E$ is the number of missing edges.
The \emph{degree} $k_e$ of an edge $e$ is the number of tetrahedra of $K$ that contain it.
$E_i$ is the number of edges of degree $i$; $\Odd$ and $\Even$ are the numbers of edges of odd and of even degree.

A \emph{vertex map} gives every vertex $v$ a vector $C_v\in\R^4$ and is extended linearly over each tetrahedron.
We assume that $0$ is not in the image of $K$. Then $K\to\R^4\setminus\{0\}$ has a degree $d$.

\subsection*{General position}
Both $P$ and the map may be moved a little. The facets of $P$ are simplices, so a small movement of the vertices does not change $K$. A small movement of the $C_v$ does not change $d$, because the image of $K$ has positive distance from $0$. All our bounds depend only on $K$ and $d$. So from now on:
\begin{itemize}
\item no five vertices of $P$ lie in one hyperplane;
\item any four of the vectors $C_v$ are linearly independent (also when the four vertices do not form a tetrahedron of $K$).
\end{itemize}
A vector $u\in\R^4$ is called \emph{general} if, for every four of the $C_v$, none of its coordinates in this basis is $0$. Almost every $u$ is general, and $-u$ is general with $u$.

\subsection*{Signs}
A tetrahedron $t=(a,b,c,e)$ of $K$, written in its orientation, has the sign
\[
s_t=\sign\det(C_a,C_b,C_c,C_e).
\]
Let $p$ and $q$ be the numbers of positive and negative tetrahedra, so $p+q=F$.
For general $u$ write $u=\sum_jc_jC_j$ over the vertices $j$ of $t$.
The degree is the number of points of $K$ that are sent to the ray of $u$, counted with signs. So, with a suitable orientation of $\R^4$,
\begin{equation}\label{eq:count}
d=\sum_{t\,:\,\text{all }c_j>0}s_t\qquad\text{for every general }u.
\end{equation}
A reflection of $\R^4$ changes $d$ to $-d$ and exchanges $p$ and $q$. The bounds in the introduction contain neither $p$ nor $q$, so it is enough to prove them for $d$ in place of $|d|$. Sections~\ref{sec:hole} to \ref{sec:proof} do not use the sign of $d$.

\begin{remark}[systems of equations]\label{rem:systems}
By Bihan \cite[Theorem~A and Lemma~3.1]{D}, under a half-space condition that holds when all maximal minors of the exponent matrix (with a row of ones) and of the coefficient matrix are nonzero, the topological degree on the positive orthant of a system of $4$ polynomial equations in $4$ variables with a common support is the degree of the vertex map on the boundary of its Newton polytope that sends each vertex to its coefficient column. Only the vertices of the Newton polytope matter \cite[Theorem~C]{D}. If the support has $N\ge V$ points, our bounds hold with $V$, $M$, $E_3$, $E_4$, $E_6$, $\Odd$ of the Newton polytope. As $2V^2-7V$ increases for $V\ge2$, this gives the last statement of Theorem~\ref{thm:sixth}.
\end{remark}

\section{Removing one vertex}\label{sec:hole}

\subsection{Two counts}
Since every triangle lies in two tetrahedra, Euler's relation $V-E+2F-F=0$ gives $F=E-V$. A triangulated $2$-sphere with $m$ vertices has $2m-4$ triangles and $3m-6$ edges.

\subsection{The hole}\label{sub:hole}
Let $v$ be a vertex, $m_v$ its number of neighbours, and $Q_v$ the convex hull of the other vertices. The other vertices are still vertices of $Q_v$, so for $V\ge6$ it is a $4$-polytope with $V-1$ vertices, and by general position its facets are tetrahedra. Every tetrahedron of $K$ without $v$ is a facet of $Q_v$, and every edge of $P$ without $v$ is an edge of $Q_v$ (same supporting hyperplane). Let $N_v$ be the set of facets of $Q_v$ that are not in $K$ (the \emph{hole} at $v$), and $i_v$ the number of edges of $Q_v$ that are not edges of $P$ (the \emph{new edges} at $v$). Put $I=\sum_vi_v$.

By the first count for $P$ and for $Q_v$: $Q_v$ has $E-m_v+i_v$ edges, hence $F-m_v+i_v+1$ facets. $K$ has $2m_v-4$ tetrahedra at $v$, so $F-2m_v+4$ tetrahedra without $v$. Hence
\begin{equation}\tag{a}\label{ea}
|N_v|=m_v-3+i_v .
\end{equation}

Let $L_v$ be the link of $v$ in $K$: the $2$-sphere of the triangles $x$ for which $v+x$ is a tetrahedron of $K$. (We write $v+x$ for the simplex spanned by $v$ and $x$.) Let $x\in L_v$. The second tetrahedron of $K$ at $x$ does not contain $v$, so it is a facet of $Q_v$. The other facet of $Q_v$ at $x$ does not contain $v$ and is not that tetrahedron, so it is not in $K$. So $x$ lies in exactly one tetrahedron of $N_v$. Conversely let a triangle $x$ lie in exactly one tetrahedron of $N_v$. The other facet of $Q_v$ at $x$ is in $K$. The second tetrahedron of $K$ at $x$ is not a facet of $Q_v$ (which has only two facets at $x$, one of them not in $K$), so it contains $v$, and $x\in L_v$. So the $2m_v-4$ triangles of $L_v$, the \emph{border} triangles, lie in one tetrahedron of $N_v$ each, and every other triangle of $N_v$ lies in two; these are the \emph{inner} triangles. Their number is
\begin{equation}\tag{b}\label{eb}
\tfrac12\bigl(4|N_v|-(2m_v-4)\bigr)=m_v-4+2i_v .
\end{equation}

All vertices of $N_v$ are neighbours of $v$: if $w$ is not a neighbour of $v$, then all tetrahedra of $K$ at $w$ are facets of $Q_v$; their link is a $2$-sphere inside the link of $w$ in $Q_v$, which is a $2$-sphere, so there are no other facets of $Q_v$ at $w$. In particular both ends of a new edge at $v$ are neighbours of $v$, because all facets of $Q_v$ at a new edge are in $N_v$.

Nothing is claimed about the shape of $N_v$ (that it is a ball, or connected); only the counts are used.

\subsection{The fan at an edge}\label{sub:fan}
Let $vu$ be an edge, $k$ its degree, and $i_{vu}$ the number of new edges at $v$ that end in $u$. The tetrahedra of $N_v$ at $u$ form the \emph{fan} of $(v,u)$. The \emph{sides} of a tetrahedron $T$ of the fan are the three triangles of $T$ that contain $u$. The link of $u$ in $Q_v$ has $m_u-1+i_{vu}$ vertices, so $2(m_u-1+i_{vu})-4$ triangles, and $2m_u-4-k$ of them come from $K$. Hence
\begin{equation}\tag{c}\label{ec}
\begin{gathered}
\text{the fan has $k-2+2i_{vu}$ tetrahedra, $k$ border sides (the tetrahedra of $K$ at $vu$),}\\
\text{and $\tfrac12\bigl(3(k-2+2i_{vu})-k\bigr)=k-3+3i_{vu}$ inner sides.}
\end{gathered}
\end{equation}
Since both ends of a new edge at $v$ are neighbours of $v$, the sum of $i_{vu}$ over $u$ is $2i_v$, and over all ordered pairs $(v,u)$ it is $2I$.

\subsection{Missing edges}\label{sub:missing}
\begin{lemma}\label{lem:I3M}
If $V\ge7$, then a missing edge $ab$ is a new edge at $v$ for at most three vertices $v$. So $I\le3M$.
\end{lemma}
\begin{proof}
Every new edge is a missing edge of $P$. Project along the line $ab$ to $\R^3$. The points $a$ and $b$ go to one point $o$. The images of the other vertices are different points, and $o$ is not in the plane of any three of them, since otherwise five vertices would lie in one hyperplane. The segment $ab$ is an edge exactly if $o$ is not in the convex hull of the images of the other vertices (separate $o$ strictly by a plane). The same holds after a vertex $v$ other than $a,b$ is removed. As $ab$ is missing, $o$ lies in that hull, so by Carath\'eodory's theorem and general position in the interior of a tetrahedron with vertices $x_1,\dots,x_4$ among the images. If the removal of $v$ makes $ab$ an edge, then $v$ is one of these four. As $V-2\ge5$, there is a fifth image point $y$. The vectors $o-x_j$ span $\R^3$ and have a relation with positive coefficients, so $y-o$ is a combination with coefficients $\ge0$ of three of them, say of all but $o-x_i$. Then $o$ is a convex combination of $y$ and the three $x_j$ with $j\ne i$. So the removal of $x_i$ does not make $ab$ an edge, and at most three vertices remain.
\end{proof}

\section{The hole seen from the map}\label{sec:seen}

Fix $v$, and let $V\ge6$. Orient the facets of $Q_v$ as its boundary, that is, by the outer side, as for $P$. Then the tetrahedra of $K$ without $v$ have the same orientation in both. For $T\in N_v$ and a triangle $x=(a,b,c)$ of $T$, written in the orientation that $T$ induces on it, let the \emph{sign of $(T,x)$} be $\sign\det(C_v,C_a,C_b,C_c)$.

If $x$ is a border triangle, this sign is $s_t$ for the tetrahedron $t=v+x$ of $K$. Indeed the second tetrahedron $t'$ of $K$ at $x$ is also a facet of $Q_v$. So $t$ and $T$ both induce on $x$ the orientation opposite to that of $t'$. Hence $t=(v,a,b,c)$ in its orientation. An inner triangle gets opposite orientations from its two tetrahedra of $N_v$. So
\begin{equation}\tag{d}\label{ed}
\text{an inner triangle is negative from exactly one of its two sides.}
\end{equation}

For $T\in N_v$ let $z(T)$ be the number of its negative triangles, $s(T)$ the number of its negative inner triangles, and
\[
c(T)=1\ \text{ if }z(T)=0,\qquad c(T)=-1\ \text{ if }z(T)=4,\qquad c(T)=0\ \text{ otherwise.}
\]
The sum of $s(T)$ over $N_v$ is $m_v-4+2i_v$ by \eqref{eb} and \eqref{ed}. Let $p_v$ and $q_v$ be the numbers of positive and negative tetrahedra of $K$ at $v$. Then $N_v$ has $q_v$ negative border triangles, and the sum of $q_v$ over $v$ is $4q$.

\begin{lemma}\label{lem:one}
Let $x_0,\dots,x_n$ be vectors in $\R^n$, any $n$ of them independent. Let $D_i$ be $(-1)^i$ times the determinant of the others in their order, and let $u$ be a vector on no hyperplane spanned by $n-1$ of them. Then the sum of $\sign(D_i)$ over those $i$ for which $u$ is in the cone of the $x_j$ with $j\ne i$ is $1$ if all $D_i>0$, $-1$ if all $D_i<0$, and $0$ otherwise.
\end{lemma}
\begin{proof}
By Cramer's rule $\sum D_ix_i=0$, and all $D_i$ are nonzero. Write $u=\sum a_jx_j$. All solutions of this equation are $a+\tau D$ with $\tau$ real. Let $J$ be the set of the $\tau$ with $a+\tau D\ge0$, a closed interval, possibly empty or unbounded. By the choice of $u$ two coordinates of $a+\tau D$ never vanish together. So $u$ is in the cone without $x_i$ exactly if the $\tau$ with $a_i+\tau D_i=0$ is an end point of $J$, each end point belongs to exactly one $i$, and $J$ is not a single point. The end point is the lower one if $D_i>0$ and the upper one if $D_i<0$. If all $D_i>0$, $J$ is a half-line with a lower end only; if all $D_i<0$, it has an upper end only; otherwise $J$ is empty or has one end of each kind.
\end{proof}

\begin{lemma}\label{lem:two}
For general $u$ let $W_v(u)$ be the sum of $s_t$ over the tetrahedra $t$ of $K$ at $v$ for which $c_j>0$ for all vertices $j$ of $t$ other than $v$. Then $W_v(u)$ is the sum of $c(T)$ over $N_v$. In particular it does not depend on $u$. We call it $w_v$.
\end{lemma}
\begin{proof}
Work in the $3$-dimensional quotient of $\R^4$ by the line of $C_v$, oriented so that a basis $(y_1,y_2,y_3)$ is positive if $\det(C_v,y_1,y_2,y_3)>0$. By general position the images of any three other $C$'s are independent there, and the image of $u$ is on no plane spanned by two of them. A tetrahedron $t=v+x$ counts in $W_v(u)$ exactly if the image of $u$ is in the cone of $x$. Now add, over all $T\in N_v$ and all triangles $x$ of $T$, the sign of $(T,x)$ times $[\text{image of $u$ in the cone of $x$}]$. The two terms of an inner triangle cancel by \eqref{ed}, and the border triangles give $W_v(u)$. For a fixed $T=(x_0,x_1,x_2,x_3)$, written in its orientation, the orientation induced on the triangle opposite $x_i$ is $(-1)^i$ times the order of the others. So the signs of the four triangles are the signs of the $D_i$ of Lemma~\ref{lem:one} with $n=3$, and $T$ gives $c(T)$.
\end{proof}

The next lemma rests on a known relation. For general $u$ let $A_i$ be the sum of $s_t$ over the tetrahedra $t$ in which $u$ has exactly $i$ negative coordinates. By Hattori and Masuda \cite[equation (3.1) with $n=4$, $m=3$, and Corollary~3.2]{HM}, $\sum_vw_v=4d+A_1$, the numbers $A_i$ do not depend on $u$, and $A_1=A_3$. As $2A_1=A_1+A_3\ge-q$, this gives the lemma. We keep our short proof, which uses only $u$ and $-u$.

\begin{lemma}\label{lem:three}
$4d\le\sum_vw_v+q/2$.
\end{lemma}
\begin{proof}
Let $n(t)$ be the number of negative coordinates of $u$ in $t$. The number of vertices $v$ of $t$ for which all other coordinates are positive is $4$ if $n(t)=0$, $1$ if $n(t)=1$, and $0$ otherwise. So the sum of the $W_v(u)$ is $4d$ plus the sum of $s_t$ over $n(t)=1$. For $-u$ it is $4d$ plus the sum of $s_t$ over $n(t)=3$, because $d$ is the same for $-u$. By Lemma~\ref{lem:two} both sums are the sum of the $w_v$. Adding,
\[
2\sum_vw_v=8d+\sum_{n(t)\in\{1,3\}}s_t\ \ge\ 8d-q.\qedhere
\]
\end{proof}

\begin{lemma}[winding numbers]\label{lem:four}
For an edge $e=vu$ of degree $k$ let $p_e$ and $q_e$ be the numbers of positive and negative tetrahedra at $e$, $p_e+q_e=k$. Let $x_j$ be the number of tetrahedra of the fan of $(v,u)$ with exactly $j$ negative sides, and $w_e=x_0-x_3$. Then
\begin{gather}
2w_e=p_e-1+i_{vu}-(x_1+x_3),\tag{e}\label{ee}\\
2w_e\le p_e-1,\quad\text{and}\quad 2w_e\le p_e-2\ \text{ if $p_e$ is even.}\tag{f}\label{ef}
\end{gather}
So $x_1+x_3\ge i_{vu}$, and $x_1+x_3\ge i_{vu}+1$ if $p_e$ is even.
\end{lemma}
\begin{proof}
By \eqref{ec} and \eqref{ed}, $x_0+x_1+x_2+x_3=k-2+2i_{vu}$ and $x_1+2x_2+3x_3=k-3+3i_{vu}+q_e$. Twice the first minus the second gives $2x_0+x_1-x_3=p_e-1+i_{vu}$, which is \eqref{ee}. For \eqref{ef} divide $\R^4$ by the plane of $C_v$ and $C_u$. As in Lemma~\ref{lem:two}, now with $n=2$ in Lemma~\ref{lem:one}, $w_e$ is the sum of $s_t$ over those tetrahedra $t$ at $e$ for which the image $u'$ of a general vector is in the open cone of the two other vertices of $t$, for every general vector. Use a general vector and its negative. The cone of two independent vectors of a plane contains at most one of $u',-u'$. So $2w_e$ is at most the number of positive $t$ at $e$ whose cone contains $u'$ or $-u'$. If $p_e\ge1$, choose the vector so that the cone of one given positive $t$ contains neither: $2w_e\le p_e-1$. If $p_e=0$, then $q_e=k\ge3$; choose $u'$ in the cone of a negative $t$: $2w_e\le-1$. If $p_e$ is even, $p_e-1$ is odd, so $2w_e\le p_e-2$. The rest follows from \eqref{ee}.
\end{proof}

By the description of $w_e$ in this proof, $w_e$ is the same for $(v,u)$ and $(u,v)$: it is the winding number around $0$ of the image of the link polygon of $e$ in the plane $\R^4/\langle C_v,C_u\rangle$.

\section{Six inequalities}\label{sec:six}

From \eqref{ea} and \eqref{eb}: the sum of $|N_v|$ over all $v$ is $2E-3V+I$. The number of negative inner triangles, each counted from its negative side, is $2E-4V+2I$ in all holes together. The number of negative border triangles in all holes is $4q$.

\begin{proposition}\label{prop:rows}
Let $V\ge6$. For every vertex map in general position:
\begin{align*}
\tag{S}\label{S}12d&\le 4F+I-V-\tfrac52q,\\
\tag{T}\label{T}4d&\le E-2V+I+E_3+\tfrac12q,\\
\tag{Z}\label{Z}4d&\le E-2V+I+\tfrac12\Odd+\tfrac12q,\\
\tag{O}\label{O}4d&\le E-2V+\tfrac12\Odd+\tfrac52q,\\
\tag{F$_{\mathrm a}$}\label{Fa}12d&\le 4F+I-V-E_4+\tfrac72q,\\
\tag{F$_{\mathrm b}$}\label{Fb}12d&\le 4F+2I-V-E_4+\tfrac32q.
\end{align*}
\end{proposition}

For $T\in N_v$ with $s$ negative inner and $z$ negative triangles let $y$, $y_1$, $x_1$ be the numbers of its vertices at which, respectively, an odd number of negative inner triangles meet, exactly one negative inner triangle meets, exactly one negative triangle (inner or border) meets. A vertex of $T$ lies on all triangles of $T$ but the opposite one. So

\begin{center}
\begin{tabular}{lccccc}\toprule
$s$ (for $y$, $y_1$), $z$ (for $x_1$) & 0 & 1 & 2 & 3 & 4\\\midrule
$y$ & 0 & 3 & 2 & 1 & 4\\
$y_1$ & 0 & 3 & 2 & 0 & 0\\
$x_1$ & 0 & 3 & 2 & 0 & 0\\\bottomrule
\end{tabular}
\end{center}

\noindent The number $x_{13}$ of vertices with $1$ or $3$ negative triangles is the row $y$ with $z$ in place of $s$. We have $c=1$ only for $z=0$, $c=-1$ for $z=4$, and $c=0$ otherwise. For $s\ge1$ this gives $c\le0$, and $c=-1$ for $s=4$. Checking the cases one by one:

\begin{center}
\begin{tabular}{lll}\toprule
 & inequality & right side at $0,1,2,3,4$\\\midrule
(g) & $c\le1-z/3$ & $1,\ \frac23,\ \frac13,\ 0,\ -\frac13$\\
(h) & $c\le1-z/3-x_1/6$ & $1,\ \frac16,\ 0,\ 0,\ -\frac13$\\
(i) & $c\le1-s/3-y_1/6$ & $1,\ \frac16,\ 0,\ 0,\ -\frac13$\\
(j) & $c\le1-s/4-y/4$ & $1,\ 0,\ 0,\ 0,\ -1$\\
(k) & $c=1-z/4-x_{13}/4$ & $1,\ 0,\ 0,\ 0,\ -1$\\\bottomrule
\end{tabular}
\end{center}

\begin{proof}[Proof of \eqref{S}]
Sum (g) over $N_v$:
\[
w_v\le(m_v-3+i_v)-\tfrac13(m_v-4+2i_v+q_v)=\tfrac13(2m_v-5+i_v-q_v)=\tfrac13(p_v+i_v-1),
\]
because $p_v=2m_v-4-q_v$. Sum over $v$ and use Lemma~\ref{lem:three}: $12d\le4p+I-V+\frac32q=4F+I-V-\frac52q$.
\end{proof}

\begin{proof}[Proof of \eqref{Fa}]
Use (h) instead of (g). The new term lowers the bound for $12d$ by half the sum of $x_1(T)$ over all holes. So it is enough that this sum is at least $2(E_4-6q)$. At most $6q$ edges lie in a negative tetrahedron. Let $e=vu$ have degree $4$ and $q_e=0$. Then $p_e=4$, and in the notation of Lemma~\ref{lem:four} $x_1+x_3\ge i_{vu}+1$. If $x_1=0$, then $x_3\ge i_{vu}+1$, and the fan has at least $3i_{vu}+3$ negative sides; but by \eqref{ec} and \eqref{ed} it has $3i_{vu}+1$. So $x_1\ge1$ in the fan of $(v,u)$, and likewise in that of $(u,v)$. Hence $12d\le4F+I-V-\frac52q-(E_4-6q)$, which is \eqref{Fa}.
\end{proof}

\begin{proof}[Proof of \eqref{Fb}]
Use (i):
\[
3\sum_vw_v\le3(2E-3V+I)-(2E-4V+2I)-\tfrac12\sum y_1=4E-5V+I-\tfrac12\sum y_1 .
\]
The fan of an edge of degree $4$ with $i_{vu}=0$ has two tetrahedra and one inner side, so exactly one of them has exactly one negative inner side. The number of pairs $(v,u)$ with $i_{vu}>0$ is at most $2I$. So $\sum y_1\ge2E_4-2I$. With Lemma~\ref{lem:three} and $4E-5V=4F-V$ this is \eqref{Fb}.
\end{proof}

\begin{proof}[Proof of \eqref{Z}]
Use (j): $\sum w_v\le(2E-3V+I)-\frac14(2E-4V+2I)-\frac14\sum y$. In the fan of $(v,u)$ the number of negative inner sides is $k-3+3i_{vu}$. If $k$ and $i_{vu}$ are even, this is odd, so some tetrahedron of the fan has an odd number of them. The number of pairs with $i_{vu}$ odd is at most $2I$. So $\sum y\ge2\,\Even-2I$, and $\sum w_v\le\frac32E-2V+I-\frac12\Even=E-2V+I+\frac12\Odd$. Use Lemma~\ref{lem:three}.
\end{proof}

\begin{proof}[Proof of \eqref{O}]
Use (k). The sum of $x_{13}(T)$ over all holes is the sum of $x_1+x_3$ over all pairs $(v,u)$, by Lemma~\ref{lem:four} at least $2I+2\,\#\{e:p_e\text{ even}\}$. If $k_e$ is even and $p_e$ is odd, then $q_e$ is odd; this happens for at most $6q$ edges. So the sum is at least $2I+2\,\Even-12q$, and
\[
\sum_vw_v\le(2E-3V+I)-\tfrac14(2E-4V+2I+4q)-\tfrac14(2I+2\,\Even-12q)=E-2V+\tfrac12\Odd+2q .
\]
Use Lemma~\ref{lem:three}.
\end{proof}

\begin{proof}[Proof of \eqref{T}]
For $T\in N_v$ let $j_+$ be the number of its positive inner triangles and $g$ the number of its vertices at which no inner triangle of $T$ meets. Then
\[
2c(T)\le j_++g .
\]
Indeed, if $c(T)=1$, then all inner triangles of $T$ are positive; if $T$ has $0$, $1$ or at least $2$ of them, the right side is $4$, $1+1$, or at least $2$. Otherwise $c(T)\le0$.
The sum of $j_+$ over $N_v$ is $m_v-4+2i_v$ by \eqref{eb} and \eqref{ed}.
Let $u$ be a vertex of $T$ at which no inner triangle of $T$ meets. Then the three triangles of $T$ at $u$ are border triangles, so they belong to three tetrahedra of $K$ at $vu$, which close up around $vu$. So $vu$ has degree $3$. These three triangles are all the border triangles of $N_v$ at $u$, and each lies in no other tetrahedron of $N_v$; so $T$ is the only member of $N_v$ that is counted at $u$. Hence the sum of $g$ over $N_v$ is at most the number $\ell_v$ of edges of degree $3$ at $v$, and $2w_v\le m_v-4+2i_v+\ell_v$. Sum over $v$: $\sum w_v\le E-2V+I+E_3$. Use Lemma~\ref{lem:three}.
\end{proof}

This proves Proposition~\ref{prop:rows}.

\begin{remark}
\eqref{S}, \eqref{T}, \eqref{Z} and \eqref{Fb} need only Lemmas~\ref{lem:one} to \ref{lem:three} and counting. Only \eqref{O} and \eqref{Fa} need winding numbers.
\end{remark}

\section{Proof of Theorem~\ref{thm:main} and consequences}\label{sec:proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Insert $F=E-V$, $E=V(V-1)/2-M$ and $I\le3M$ (Lemma~\ref{lem:I3M}; $I$ has a positive coefficient wherever it occurs).

\begin{center}
\begin{tabular}{llll}\toprule
bound & sum of rows & before inserting $E$ and $I$ & $q$\\\midrule
\eqref{b1} & \eqref{S} & $12d\le4E-5V+I$ & $-\frac52$\\
\eqref{b2} & \eqref{S}${}+5$\eqref{T} & $32d\le9E-15V+6I+5E_3$ & $0$\\
\eqref{b3} & \eqref{S}${}+5$\eqref{Z} & $32d\le9E-15V+6I+\frac52\Odd$ & $0$\\
\eqref{b4} & \eqref{S}${}+{}$\eqref{O} & $16d\le5E-7V+I+\frac12\Odd$ & $0$\\
\eqref{b5} & $7$\eqref{S}${}+5$\eqref{Fa} & $144d\le48E-60V+12I-5E_4$ & $0$\\
\eqref{b6} & $3$\eqref{S}${}+5$\eqref{Fb} & $96d\le32E-40V+13I-5E_4$ & $0$\\\bottomrule
\end{tabular}
\end{center}

\noindent For example \eqref{b4}: $16d\le\frac52V(V-1)-5M-7V+3M+\frac12\Odd$; times $2$ this is \eqref{b4}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:noM}]
Add $18$ times \eqref{b1} and \eqref{b2}, divide by $5$. Add $18$ times \eqref{b4} and $4$ times \eqref{b3}, divide by $2$. Add $7$ times \eqref{b5} and $6$ times \eqref{b6}, divide by $5$.
\end{proof}

\begin{proposition}\label{prop:small}
Theorem~\ref{thm:main} and Corollary~\ref{cor:noM} hold also for $V=5$ and $V=6$.
\end{proposition}
\begin{proof}
For $V=5$, $|d|\le1$ by Lemma~\ref{lem:one} with $n=4$, and with $M=0$, $E_3=\Odd=10$, $E_4=0$ all six right sides divided by their factors are at least $1$. For $V=6$ there are two combinatorial types. If $M=0$, then $I=0$, and the proof goes through ($V\ge7$ was used only for $I\le3M$). If $M=1$, then $P$ is a double pyramid over a tetrahedron, with $E=14$, $F=8$. The missing edge $ab$ becomes an edge when any one of the four other vertices is removed, so $I=4$; \eqref{S} gives $12|d|\le30$, so $|d|\le2$, and with $E_3=\Odd=8$ and $E_4=6$ all six right sides divided by their factors are at least $2$. The corollary follows from the theorem as before.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sixth}]
The inequality is \eqref{b1} without $M$. The lower bound for $c^*$ is \cite[Theorem~5.2]{P1}: the cyclic polytopes with odd $V$ have vertex maps with $|d|=(V-1)(V-3)/8$. For the statement on systems see Remark~\ref{rem:systems}.
\end{proof}

\begin{remark}
Theorem~\ref{thm:sixth} replaces the constant $\frac3{16}$ of \cite[Theorem~4.1]{P1}.
\end{remark}

\subsection{These are the best sums}
\begin{proposition}\label{prop:best}
Given $V$, $M$, $E_3$, $E_4$, $\Odd$, let $B$ be the smallest of the six right sides of Theorem~\ref{thm:main}, each divided by its left factor. Then $B$ is the largest real $d$ for which the six inequalities of Proposition~\ref{prop:rows} hold with some real $I$ and $q$, $0\le I\le3M$ and $q\ge0$.
\end{proposition}
\begin{proof}
That $d\le B$ was just shown. For the converse let $d=B$, put $I=3M$, and let $q=\frac25(4F+I-V-12d)$ be the largest $q$ that \eqref{S} allows. Then $q\ge0$ is the bound \eqref{b1}, and \eqref{S} holds with equality. In each of the bounds \eqref{b2} to \eqref{b6}, $q$ cancels in a sum of \eqref{S} and one other row with positive factors, and $I=3M$ was inserted. So, given equality in \eqref{S}, the other row holds exactly if the bound holds.
\end{proof}
So no other way of adding the six inequalities gives a better bound; a better constant needs a new inequality. In particular \eqref{b7} to \eqref{b9} say nothing new when $M$ is known.

\subsection{Leading constants}
Let $c$ be the upper limit of $|d|/V^2$ along a sequence of polytopes and maps with $V\to\infty$. Upper bounds for $c$ are:

\begin{center}
\begin{tabular}{lll}\toprule
condition on the sequence & any $M$ & $M=o(V^2)$\\\midrule
none & $\frac16$ & $\frac16$\\
$\Odd\le(\frac13-\varepsilon)V^2$ & $\frac16-\frac{19}{416}\varepsilon$ & $\frac16-\frac5{64}\varepsilon$\\
$E_3\le(\frac16-\varepsilon)V^2$ & $\frac16-\frac1{28}\varepsilon$ & $\frac16-\frac5{32}\varepsilon$\\
$E_4\ge\varepsilon V^2$ & $\frac16-\frac{19}{432}\varepsilon$ & $\frac16-\frac5{96}\varepsilon$\\
$\Odd=o(V^2)$ & $\frac{63}{416}=0.15144\ldots$ & $\frac9{64}=0.140625$\\
$E_3=o(V^2)$ & $\frac9{56}=0.16071\ldots$ & $\frac9{64}$\\
$\Odd=o(V^2)$ and $\min(p,q)=o(V^2)$ & $\frac18$ & $\frac18$\\
$E_3=o(V^2)$ and $\min(p,q)=o(V^2)$ & $\frac9{56}$ & $\frac18$\\\bottomrule
\end{tabular}
\end{center}

\noindent The lines with $\varepsilon$ are meant for small $\varepsilon>0$. In the last two lines take $d\ge0$ after a reflection. If $q=o(V^2)$, use \eqref{O}, and \eqref{T} together with \eqref{b1}; if $p=o(V^2)$, then $d\le p$ gives $c=0$.
Cyclic polytopes have $M=0$, $\Odd\le2V$ and $E_3=V$ for $V\ge7$, and for odd $V$ there are maps on them with $d=(V-1)(V-3)/8$ and $q=0$ \cite[Theorem~5.2]{P1}. So in the last four lines the true constant is at least $\frac18$, and $\frac18$ is exact where it stands in the table.

\begin{corollary}[near $\frac16$]\label{cor:near}
Let $V\ge7$, $\delta\ge0$ and $|d|\ge(\frac16-\delta)V^2$. Then
\begin{gather*}
M\le12\,\delta V^2,\qquad \min(p,q)\le\tfrac{24}5\delta V^2,\qquad
E_3\ge\bigl(\tfrac16-28\,\delta\bigr)V^2,\\
\Odd\ge\bigl(\tfrac13-\tfrac{416}{19}\delta\bigr)V^2,\qquad
E_4\le\tfrac{432}{19}\delta V^2,\qquad E_6\le108\,\delta V^2 .
\end{gather*}
If $M=0$, then $E_6\le\frac{192}5\delta V^2$.
\end{corollary}
\begin{proof}
Use \eqref{b1}; \eqref{S} for the map or its mirror image together with $4F+I-V\le2V^2-7V-M$; then \eqref{b7}, \eqref{b8}, \eqref{b9}. The statements on $E_6$ follow from \eqref{b11} and \eqref{b12}, which are proved in Section~\ref{sec:sixes}.
\end{proof}

\subsection{Inequality \texorpdfstring{\eqref{O}}{(O)} for closed $3$-manifolds}
\begin{proposition}\label{prop:closed}
Let $K$ be a closed oriented triangulated $3$-manifold (a simplicial complex) with $V$ vertices, $E$ edges and $M=V(V-1)/2-E$, and let a vertex map to $\R^4$ avoid $0$. Let $q$ be the number of negative tetrahedra after a small movement to general position. Then
\[
8d\le2E-4V+\Odd+5q=V^2-5V-2M+\Odd+5q .
\]
\end{proposition}
\begin{proof}
For general $u$ let $m(t)$ be the number of positive coordinates of $u$ in $t$. For a vertex $v$ let $W_v(u)$ be as in Lemma~\ref{lem:two}, and for an edge $e$ let $W_e(u)$ be the sum of $s_t$ over the $t$ at $e$ in which the two coordinates outside $e$ are positive. Counting vertices and edges of $t$, the sum of the $W_v(u)$ is the sum of $s_t\binom{m(t)}3$, and the sum of the $W_e(u)$ is the sum of $s_t\binom{m(t)}2$. For $m=0,\dots,4$ one has $\binom m3-\binom m2+m-1=[m=4]-[m=0]$. Multiply by $s_t$ and add over $t$: the right side gives $d-d=0$, since $d$ can be computed from $u$ and from $-u$. Add the results for $u$ and $-u$ ($m$ becomes $4-m$):
\begin{equation}\label{eq:edgevertex}
\sum_v\bigl(W_v(u)+W_v(-u)\bigr)=\sum_e\bigl(W_e(u)+W_e(-u)\bigr)-2(p-q).
\end{equation}
(This relation, too, follows from \cite[equation (3.1) and Corollary~3.2]{HM}, for every closed oriented $K$.) As in Lemma~\ref{lem:three} the left side is at least $8d-q$. The link of $e$ is a closed polygon; $W_e(u)$ is the winding number around $0$ of its image in the plane $\R^4/\langle C_v,C_u\rangle$, $e=vu$. So it does not depend on $u$, and $W_e(u)+W_e(-u)\le p_e-1$, or $p_e-2$ if $p_e$ is even, by the argument for \eqref{ef}. The sum of the $p_e$ is $6p$, and at least $\Even-6q$ of them are even. So
\[
8d\le6p-E-\Even+6q-2(p-q)+q=4F+5q-E-\Even,
\]
and $F=E-V$ holds for closed $3$-manifolds.
\end{proof}

Our proofs of the other five inequalities use the hole, and so convexity; we do not know whether those inequalities hold without it. If $q=0$, the proposition gives $8d\le V^2-5V-2M+\Odd$; for the cyclic maps above the two sides differ by $V-3$.

\section{Edges of degree \texorpdfstring{$6$}{6}}\label{sec:sixes}

We keep the notation of Sections~\ref{sec:setting} to \ref{sec:six}. Let $vu$ be an edge. For the tetrahedra $T$ in the fan of $(v,u)$ let $D_v(u)$ be the set of the triangles $T$ minus $u$. An inner side $uxy$, or the pair $xy$, is called a \emph{diagonal} of $D_v(u)$. For $T$ in the fan let $j(T)$ be the number of its negative inner sides.

\subsection{The two holes at an edge}
Let $V\ge7$ and let $R$ be the convex hull of the vertices other than $u$ and $v$. It is a $4$-polytope with at least five vertices, and its facets are tetrahedra. A facet $T$ of a polytope is \emph{visible} from a point $z$ if $z$ and the polytope lie on different sides of the hyperplane of $T$. So $N_u$ is the set of facets of $Q_u$ that are visible from $u$. Let $W$ be the set of facets of $R$ that are visible from $u$ and from $v$. Boundaries of sets of tetrahedra are taken mod $2$: the triangles that lie in an odd number of them.

\begin{lemma}\label{lem:five}
\begin{enumerate}
\item[(i)] The facets of $R$ that are not facets of $Q_v$ (the hole of $u$ in $Q_v$) are the tetrahedra of $N_u$ without $v$, and $W$; no tetrahedron belongs to both.
\item[(ii)] The boundary of $W$ is the mod $2$ sum of $D_v(u)$ and $D_u(v)$.
\item[(iii)] Let $xy$ be an edge of a tetrahedron of $W$. Then $x$ and $y$ lie in a common triangle of $D_v(u)$ or of $D_u(v)$, or $xy$ is an edge neither of $Q_v$ nor of $Q_u$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) The hole of $u$ in $Q_v$ is the set of facets of $R$ visible from $u$. A facet of $R$ is a facet of $Q_u$ exactly if it is not visible from $v$, and every facet of $Q_u$ without $v$ is a facet of $R$. So the facets of $R$ that are visible from $u$ and not from $v$ are the tetrahedra of $N_u$ without $v$.

(ii) Let $A$ be the set of triangles without $v$ of the link of $u$ in $K$, and $G$ the set of the triangles $vxy$ with $xy$ an edge of the link polygon of $vu$. The boundary of $N_u$ is the link of $u$ in $K$, which is $A+G$ (Section~\ref{sub:hole}). The tetrahedra of $N_u$ at $v$ are $v+x$, $x\in D_u(v)$. By Section~\ref{sub:fan} a pair $xy$ lies in one triangle of $D_u(v)$ if it is an edge of the link polygon, and in two if it is a diagonal. So the boundary of these tetrahedra is $D_u(v)+G$, and that of the tetrahedra of $N_u$ without $v$ is $A+D_u(v)$. By Section~\ref{sub:hole} for $Q_v$ and its vertex $u$, the boundary of the hole of $u$ in $Q_v$ is the link of $u$ in $Q_v$. The tetrahedra of $Q_v$ at $u$ are those of $K$ without $v$ and those of $N_v$, so this link is $A+D_v(u)$. Now use (i).

(iii) If all facets of $R$ at $xy$ were visible from $u$, then $xy$ would not be an edge of $Q_v$, the hull of $R$ and $u$. The same holds for $v$ and $Q_u$. So if $xy$ is an edge of $Q_v$ or of $Q_u$, some facet of $R$ at $xy$ is not in $W$. The facets of $R$ at $xy$ form a circle, one of them is in $W$ and one is not; so some triangle $xyz$ lies in exactly one tetrahedron of $W$. By (ii) $xyz$ is a triangle of $D_v(u)$ or of $D_u(v)$.
\end{proof}

\begin{lemma}\label{lem:sixdiag}
Let $xy$ be a diagonal of $D_v(u)$ and of $D_u(v)$. Then $xy$ is a missing edge of $P$.
\end{lemma}
\begin{proof}
Suppose $xy$ is an edge of $P$. Look at $P$ along the line $xy$: in the $3$-dimensional quotient the other vertices span rays that form a pointed cone, and $xyz$ is a triangle of $P$ exactly if the ray of $z$ is extreme in it. The same holds after a vertex other than $x,y$ is removed. The triangle $uxy$ lies in two tetrahedra of $N_v$. So both facets of $Q_v$ at $uxy$ are not in $K$. Hence $uxy$ is not a triangle of $K$: otherwise one of the two tetrahedra of $K$ at $uxy$ would not contain $v$ and would be a facet of $Q_v$. So the ray of $u$ is not extreme for $P$, but it is after $v$ is removed. Hence the ray of $v$ is extreme for $P$, since the removal of a ray that is not extreme does not change the cone. So $vxy$ is a triangle of $K$. But $vxy$ lies in two tetrahedra of $N_u$, and by the same argument it is not a triangle of $K$, a contradiction.
\end{proof}

\begin{proposition}[all edges present]\label{prop:stack}
Let $M=0$ and let $vu$ be an edge of degree $k$. Then $D_v(u)$ and $D_u(v)$ are triangulations of the link polygon of $vu$ without common diagonal, $|W|=k-3$, and for $k>3$ their union is a stacked $2$-sphere: the boundary of the $3$-ball $W$, whose $k-3$ tetrahedra are glued one after the other along triangles.
\end{proposition}
\begin{proof}
The link of $u$ in $Q_v$ is a $2$-sphere. The tetrahedra of $K$ at $u$ without $v$ give the link of $u$ in $K$ without the open star of $v$, a disc bounded by the link polygon. The fan gives the other triangles, so $D_v(u)$ is a disc with the same border. A vertex inside the first disc lies in no triangle of the second, and the $2$-sphere has no other vertices because $i_{vu}=0$. So $D_v(u)$ is a triangulation of the $k$-gon without further vertices. By Lemma~\ref{lem:sixdiag} there is no common diagonal. For $k=3$ both sets are the same triangle; by Lemma~\ref{lem:five}(iii) the edges of $W$ lie in this triangle, so $W$ is empty. For $k>3$ the two discs have only the polygon in common, so their union $S$ is a $2$-sphere with $k$ vertices and $3k-6$ edges, embedded in the $3$-sphere formed by the facets of $R$. By Alexander's theorem \cite{Alex} $S$ bounds two $3$-balls there, and since the boundary of $W$ is $S$, $W$ is one of them. By Lemma~\ref{lem:five}(iii) all edges and vertices of $W$ lie on $S$ (every $xy$ is an edge of $Q_v$). Counting $k$ vertices, $3k-6$ edges, $f$ triangles and $h$ tetrahedra in the ball, $k-(3k-6)+f-h=1$ and $4h=2f-(2k-4)$ give $h=k-3$. If $W$ has more than one tetrahedron, it has an inner triangle. The border of this triangle lies on $S$, so the triangle cuts $W$ into two smaller balls, again without inner edges and vertices. Induction gives the last statement.
\end{proof}

For $k=6$ only the following is needed; it does not use Alexander's theorem.

\begin{lemma}\label{lem:eight}
Let $vu$ be an edge of degree $6$ with $i_{vu}=i_{uv}=0$. Then at least one of the following holds:
\begin{enumerate}
\item[(A)] one of the two fans of $(v,u)$ and of $(u,v)$ contains a $T$ with $j(T)=1$;
\item[(B)] there is a missing edge $xy$ of $P$ that is an edge of $R$, and it is an edge of both $Q_u$ and $Q_v$ or of neither.
\end{enumerate}
\end{lemma}
\begin{proof}
As $i_{vu}=0$, $D_v(u)$ is a triangulation of the hexagon $123456$ (the link polygon) without further vertices, by the first lines of the proof of Proposition~\ref{prop:stack}. It has $4$ triangles and $3$ diagonals. By \eqref{ed} every diagonal is negative from exactly one side, so the sum of the $j(T)$ over the fan is $3$. Suppose no $j(T)$ is $1$. Then one $T$ has $j=3$ and the others have $j=0$. So one triangle of $D_v(u)$ has three diagonals as edges: it is $135$ or $246$, and $D_v(u)$ consists of it and three triangles with two polygon edges each. Suppose that also no $j(T)=1$ in the fan of $(u,v)$; then the same holds for $D_u(v)$.

If both have the same middle triangle, say $135$, then $13$ is a common diagonal. By Lemma~\ref{lem:sixdiag} it is a missing edge of $P$. It is an edge of $Q_v$ and of $Q_u$, because it lies in tetrahedra of $N_v$ and of $N_u$, and so also an edge of $R$. This is (B).

If the middle triangles are different, $D_v(u)$ and $D_u(v)$ have no common triangle. So by Lemma~\ref{lem:five}(ii) $W$ has a boundary of $8$ triangles and is not empty. Let $T\in W$. In the two triangulations together, the pairs that lie in a common triangle are the $12$ edges of an octahedron: all pairs of $1,\dots,6$ except $14$, $25$, $36$. If $T$ has a vertex $z$ that is not among $1,\dots,6$, then each edge of $T$ at $z$ lies in no triangle of $D_v(u)$ or $D_u(v)$. Otherwise $T$ has four of the vertices of the octahedron, and among them there is an opposite pair. So in both cases $T$ has an edge $xy$ that lies in no triangle of $D_v(u)$ or $D_u(v)$. By Lemma~\ref{lem:five}(iii) $xy$ is an edge neither of $Q_v$ nor of $Q_u$, hence not of $P$, but it is an edge of $R$. This is (B).
\end{proof}

If all edges are present, (B) is impossible. So then every edge of degree $6$ satisfies (A).

\begin{lemma}\label{lem:nine}
Let $V\ge8$, let $ab$ be a missing edge, let $\kappa$ be the number of vertices $v$ for which $ab$ is an edge of $Q_v$ (the \emph{critical} vertices), and let $j_{ab}$ be the number of pairs $\{u,v\}$ of vertices for which $ab$ is an edge of the hull of the vertices other than $u,v$ and either both or none of $u,v$ are critical. Then $\kappa\le3$, and
\begin{center}
\begin{tabular}{lcccc}\toprule
$\kappa$ & 0 & 1 & 2 & 3\\\midrule
$j_{ab}\le{}$ $(V\ge9)$ & 6 & 3 & 2 & 3\\
$j_{ab}\le{}$ $(V=8)$ & 9 & 5 & 3 & 3\\\bottomrule
\end{tabular}
\end{center}
\end{lemma}
\begin{proof}
Project along the line $ab$ as in Lemma~\ref{lem:I3M}. Let $y_1,\dots,y_n$, $n=V-2$, be the images of the other vertices and take the image of $a$ and $b$ as origin. Any three of the $y_j$ are linearly independent. After removal of a set of vertices, $ab$ is an edge exactly if $0$ is not in the convex hull of the remaining $y_j$. Let $\Pi$ be the set of all $(\tau_1,\dots,\tau_n)$ with $\tau_j\ge0$, $\sum\tau_j=1$, $\sum\tau_jy_j=0$. As $ab$ is missing, $0$ is an inner point of the hull of the $y_j$, so $\Pi$ contains a point with all $\tau_j>0$, and $\Pi$ is a polytope of dimension $n-4$. At a vertex of $\Pi$ the $y_j$ with $\tau_j>0$ are affinely independent, so there are at most four of them, and at least four, since any three $y_j$ are linearly independent. So every vertex of $\Pi$ lies on exactly $n-4$ of the hyperplanes $\tau_j=0$. Hence $\Pi$ is a simple polytope, and each nonempty $\Pi_j=\{\tau\in\Pi:\tau_j=0\}$ is a facet, different for different $j$. The vertex belonging to $y_j$ is critical exactly if $\Pi_j$ is empty. So $\Pi$ has $n-\kappa$ facets, and $\kappa\le3$ because a polytope of dimension $n-4\ge1$ has at least $n-3$ facets. A pair of vertices that are not critical is counted in $j_{ab}$ exactly if their facets $\Pi_i,\Pi_j$ are disjoint.

For $V\ge9$ the dimension $m=n-4$ is at least $3$, and the polytope dual to $\Pi$ is simplicial with $m+4-\kappa$ vertices. Two facets of $\Pi$ are disjoint exactly if the corresponding vertices of the dual are not joined by an edge. By the lower bound theorem (Barnette \cite{Bar}) the dual has at least $m(m+4-\kappa)-m(m+1)/2$ edges, so at most $(4-\kappa)(3-\kappa)/2$ pairs are not joined. All $\kappa(\kappa-1)/2$ pairs of critical vertices are counted too ($ab$ stays an edge if a further vertex is removed). The sum is $6,3,2,3$. For $V=8$, $\Pi$ is a polygon with $6-\kappa$ sides; it has $9,5,2,0$ pairs of disjoint sides, together with the critical pairs $9,5,3,3$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:six}}
Let $J$ be the number of edges of degree $6$ with $i_{vu}=i_{uv}=0$ for which (A) of Lemma~\ref{lem:eight} fails. (It depends on $P$ and on the map.) Then
\begin{equation}\tag{F$_{\mathrm c}$}\label{Fc}
12d\le4F+2I+\tfrac12J-V-E_4-\tfrac12E_6+\tfrac32q .
\end{equation}
\begin{proof}[Proof of \eqref{Fc}]
By the table row (i) of Section~\ref{sec:six}, $12d\le4F+I-V+\frac32q-\frac12\sum y_1$, where $y_1(T)$ is the number of vertices $u$ of $T$ with $j(T)=1$ in the fan of $(v,u)$ (see the proof of \eqref{Fb}). So $\sum y_1$ is the number of the $T$ with $j(T)=1$, counted over the fans of all ordered pairs $(v,u)$. An edge of degree $4$ gives at least one such $T$ in each of its two fans, if there is no new edge at $v$ that ends in $u$. An edge of degree $6$ with $i_{vu}=i_{uv}=0$ gives at least one in its two fans together, unless it is one of the $J$ edges. At most $2I$ ordered pairs have $i_{vu}>0$, and each of them spoils at most one count. So $\sum y_1\ge2E_4+E_6-2I-J$.
\end{proof}

\begin{proof}[Proof of \eqref{b12}]
If $M=0$, then $I=J=0$. Add $3$\eqref{S} and $5$\eqref{Fc}: $q$ cancels and $96d\le8(4F-V)-5E_4-\frac52E_6$ with $4F-V=2V^2-7V$. This is \eqref{b12} for $d$. For $-d$ use a reflection; $E_4$ and $E_6$ do not change.
\end{proof}

\begin{proof}[Proof of \eqref{b10} and \eqref{b11}]
An edge of degree $6$ has six link vertices, so for $V=7$ there is none, $J=0$, and \eqref{Fc} is \eqref{Fb}. Since then $I\le3M$, the sums below give both bounds. Let $V\ge8$. By Lemma~\ref{lem:eight} every edge counted in $J$ gives a pair $\{u,v\}$ that is counted in $j_{ab}$ for some missing edge $ab$, and different edges give different pairs. So $J\le\sum j_{ab}$, and $I=\sum\kappa_{ab}$, over the $M$ missing edges.

For \eqref{b10} take $3$\eqref{S}${}+5$\eqref{Fc}: $96d\le32E-40V+13I+\frac52J-5E_4-\frac52E_6$. For $\kappa=0,1,2,3$ Lemma~\ref{lem:nine} gives $13\kappa+\frac52j_{ab}\le22.5,\ 25.5,\ 33.5,\ 46.5$. So $13I+\frac52J\le46.5M$. Insert $E=V(V-1)/2-M$: $96d\le16V^2-56V+14.5M-5E_4-\frac52E_6$. Times $2$ this is \eqref{b10}.

For \eqref{b11} take $55$\eqref{S}${}+29$\eqref{Fa}${}+24$\eqref{Fc}: $q$ cancels $(-137.5+101.5+36=0)$, and
\[
1296d\le108(4E-5V)+132I+12J-53E_4-12E_6 .
\]
By Lemma~\ref{lem:nine}, $132\kappa+12j_{ab}\le108,\ 192,\ 300,\ 432$, so $132I+12J\le432M$, which cancels the $-432M$ in $432E$. What remains is $216V^2-756V-53E_4-12E_6$.
\end{proof}

\begin{remark}
For $M=0$ the new inequality does not lower the constant $\frac16$ either. For given $V$, $E_3$, $E_4$, $E_6$, $\Odd$ and $M=0$ the largest real $d$ that \eqref{S}, \eqref{T}, \eqref{Z}, \eqref{O}, \eqref{Fa}, \eqref{Fb}, \eqref{Fc} allow for some real $q\ge0$ is the smallest of the four right sides of \eqref{b2}, \eqref{b3}, \eqref{b4}, \eqref{b12}, each divided by its left factor. Indeed \eqref{Fa} and \eqref{Fb} follow from \eqref{Fc} when $I=J=0$, the bound \eqref{b1} is never smaller than \eqref{b12}, and the argument of Proposition~\ref{prop:best} applies to the other rows.
\end{remark}

\section{Exact identities}\label{sec:identities}

In this section $V\ge6$, the vertex map is in general position, and $d$ may have any sign. The identities (I2) to (I4) and those of Subsection~\ref{sub:oneless} are not needed for the bounds above.

\subsection{Counting negative coordinates}
For general $u$ let $A_i$ be the sum of $s_t$ over the tetrahedra $t$ of $K$ in which $u$ has exactly $i$ negative coordinates. So $A_0=d$, and $A_4=d$ because $-u$ gives the same degree. In the notation of Hattori and Masuda \cite[Section~3]{HM}, $A_i=h_{4-i}$, and the sums of the $w_v$ and of the $w_e$ are their $e_1$ and $e_2$. That the $A_i$ do not depend on $u$, that $A_i=A_{4-i}$, and the relations $\sum_vw_v=4A_0+A_1$ and $\sum_ew_e=6A_0+3A_1+A_2$ are theirs (equation (3.1) and Corollary~3.2); (I1) below is a combination of these. We did not find (I2) to (I4) or the statements on $\Delta$ there. For five vertices $X$ let $\partial X$ be the boundary of the simplex $X$, oriented by its outer side. We fix the \emph{boundary rule}: if $x_0,\dots,x_4$ is a positively oriented order of $X$, the tetrahedron $X\setminus x_k$ carries $(-1)^k$ times the order of the other four (outer normal first). The tetrahedra of $K$ carry the orientation they have in $\partial(t+z)$ for any further vertex $z$, and those of the boundary of $Q_v$ likewise. With the opposite rule all tetrahedra change sign: $d$, the $A_i$ and $p-q$ change sign. Below, this would exchange $\Delta$ with $F/2-\Delta$ and odd sets of five vertices with even ones. $X$ is \emph{positively spanning} if $0$ is a combination of its five vectors with positive coefficients. Then, by Lemma~\ref{lem:one} with $n=4$, the five tetrahedra of $\partial X$ have the same sign; call it $g(X)$. If $X$ is not positively spanning, put $g(X)=0$. In both cases $g(X)$ is the degree on $\partial X$.

\begin{proposition}\label{prop:ids}
\begin{enumerate}
\item[(I1)] $\sum_ew_e-\sum_vw_v=p-q$.
\item[(I2)] For every vertex $w$,
\[
d=\sum_{\substack{t\not\ni w\\ w+t\text{ positively spanning}}}s_t
\qquad\text{and}\qquad
d=w_w+\sum_{\substack{t\not\ni w\\ C_w\text{ in the cone of }t}}s_t .
\]
\item[(I3)] $V\,d=\sum_Xg(X)\,k(X)$ over all sets $X$ of five vertices, where $k(X)$ is the number of tetrahedra of $\partial X$ that belong to $K$.
\item[(I4)] $d(P)-d(Q_v)=\sum_{T\in N_v}g(v+T)$ for every vertex $v$, where $d(Q_v)$ is the degree of the same map on the boundary of $Q_v$.
\end{enumerate}
\end{proposition}
\begin{proof}
(I1) By Lemma~\ref{lem:three} the sum of the $w_v$ is $4A_0+A_1$, and with $-u$ it is $4A_4+A_3$. So $A_3=A_1$. By the proof of Lemma~\ref{lem:four} the sum of the $w_e$ is $6A_0+3A_1+A_2$. And $p-q=2d+2A_1+A_2$. Subtract. (This is also \eqref{eq:edgevertex}.)

(I2) Compute $d$ with a general $u$ near $-C_w$. For $t$ at $w$ the coordinate of $u$ at $w$ is near $-1$, so $t$ does not count. For $t$ without $w$ all coordinates of $-C_w$ in $t$ are nonzero by general position, and they are all positive exactly if $w+t$ is positively spanning. Then take a general $u$ near $C_w$. For $t$ at $w$ the coordinate at $w$ is near $1$, so $t$ counts exactly if the three others are positive; together these $t$ give $w_w$ (Lemma~\ref{lem:two}). For $t$ without $w$ the condition is that $C_w$ lies in the cone of $t$.

(I3) Sum the first formula of (I2) over $w$. The pair $(t,w)$ belongs to $X=w+t$. $P$ and the simplex $X$ lie on the same side of $t$, so $t$ has the same orientation in both boundaries, and $s_t=g(X)$.

(I4) The simplices $v+T$, $T\in N_v$, fill the part of $P$ outside $Q_v$. So the boundary of $P$ minus the boundary of $Q_v$ is the sum of the oriented boundaries of the $v+T$, and the degree is additive.
\end{proof}

\begin{remark}\label{rem:kX}
(a) If all edges are present, then $k(X)\le3$: four tetrahedra of $\partial X$ share a vertex; if they are in $K$, they close its link, and it has only four neighbours. Moreover $k(X)=3$ exactly if $X$ consists of an edge of degree $3$ and its three link vertices, and $k(X)\ge2$ exactly if $X$ consists of a triangle of $K$ and its two opposite vertices.

(b) Let $s'_T$ be the sign of $T\in N_v$ as a facet of $Q_v$. Then $c(T)=-s'_T$ if $v+T$ is positively spanning, $c(T)=s'_T$ if $C_v$ lies in the cone of $T$, and $c(T)=0$ otherwise. For if $C_v=\sum m_jC_j$ over the vertices $j$ of $T$, the triangle of $T$ opposite $j$ has the sign $s'_T\sign(m_j)$ by Cramer's rule. As $v$ lies on the outer side of $T$, $g(v+T)=-s'_T$ if $v+T$ is positively spanning.
\end{remark}

\begin{proposition}[two edges of degree $3$ in one triangle]\label{prop:33}
If two edges $ab$, $ac$ of a triangle $abc$ of $K$ have degree $3$, then $a$ has exactly four neighbours. So if all edges are present and $V\ge6$, no triangle has two edges of degree $3$, and $3E_3\le2F$.
\end{proposition}
\begin{proof}
Let $abcx$ and $abcy$ be the tetrahedra at $abc$. The link of $ab$ is the triangle $cxy$, that of $ac$ is the triangle $bxy$. So $abcx$, $abcy$, $abxy$, $acxy$ are in $K$, and they close the link of $a$. With all edges present $a$ has $V-1\ge5$ neighbours. For the last statement count pairs (edge of degree $3$, triangle): each such edge lies in three triangles, each of the $2F$ triangles has at most one.
\end{proof}
Without the condition on the edges the second statement is false: in a stacked polytope a vertex with four neighbours has four edges of degree $3$.

\subsection{One vertex less, and any triangulation}\label{sub:oneless}
Put
\[
\Delta(P)=A_1+\tfrac12q .
\]
Since $A_1=A_3$, $\Delta(P)$ is half the number of positive tetrahedra with an odd number of negative coordinates plus half the number of negative tetrahedra with an even number of them. So $\Delta(P)\ge0$. It does not depend on $u$, because $\sum w_v=4d+A_1$. If the orientation of $\R^4$ is reversed, $\Delta$ becomes $F/2-\Delta$; so we fix an orientation of the space of $P$ and of $\R^4$ in what follows.

For five vertices $X$ and $x\in X$ let $\lambda_x(X)$ be the sign of the tetrahedron $X\setminus x$ in $\partial X$. Call $X$ \emph{odd} or \emph{even} by the number $j$ of its positive $\lambda_x$. By Lemma~\ref{lem:two} the numbers $w_x$ of the simplex $X$ add up to $5,1,0,0,-1,-5$ for $j=5,4,3,2,1,0$, and this is $4g(X)+A_1(X)$. So
\begin{equation}\label{eq:simplex}
A_1(X)=1,1,0,0,-1,-1\ \text{ for }j=5,4,3,2,1,0,\qquad \Delta(X)=1+\tfrac12[j\text{ even}].
\end{equation}

\begin{proposition}\label{prop:less}
For every vertex $v$, $2\Delta(P)-2\Delta(Q_v)=1-i_v+\even_v$, where $\even_v$ is the number of $T\in N_v$ for which $v+T$ is even.
\end{proposition}
\begin{proof}
As sums of oriented tetrahedra, the boundary of $P$ minus that of $Q_v$ is the sum of the boundaries of the simplices $v+T$, $T\in N_v$. In this sum $T$ has the orientation opposite to its orientation on $Q_v$, so $T$ is negative on $Q_v$ exactly if $\lambda_v(v+T)>0$. $A_1$ is additive, so
\[
2\Delta(P)-2\Delta(Q_v)=\sum_{T\in N_v}\bigl(2A_1(v+T)-[\lambda_v>0]\bigr)+q_v .
\]
Let $a$ be the number of positive $\lambda_x$ with $x\in T$. In all ten cases $2A_1(v+T)-[\lambda_v>0]=(a-3)+[v+T\text{ even}]$:
\begin{center}
\begin{tabular}{lrrrrr}\toprule
$a$ & 4 & 3 & 2 & 1 & 0\\\midrule
$\lambda_v>0$ & $1$ & $1$ & $-1$ & $-1$ & $-3$\\
$\lambda_v<0$ & $2$ & $0$ & $0$ & $-2$ & $-2$\\\bottomrule
\end{tabular}
\end{center}
Here $4-a$ is the number $z(T)$ of negative triangles of $T$ seen from $C_v$. By \eqref{ea} and \eqref{eb}, $|N_v|=m_v-3+i_v$, and the numbers $z(T)$ add up to $m_v-4+2i_v+q_v$. So the sum of $a-3=1-z(T)$ is $1-i_v-q_v$.
\end{proof}

\begin{corollary}\label{cor:order}
Remove vertices one after the other until the set $S$ is left, $|S|\ge5$. Let $i_k$ and $\even_k$ be the numbers of Proposition~\ref{prop:less} at the $k$-th step. Then $2\Delta(P)=2\Delta(\conv S)+\sum_k(1-i_k+\even_k)$, the $i_k$ add up to at most $M$, and
\[
2\Delta(\conv S)\le2\Delta(P)-(V-|S|)+M .
\]
\end{corollary}
\begin{proof}
Add Proposition~\ref{prop:less} over the steps. An edge that appears at some step is a missing edge of $P$ and stays an edge as long as both ends are there. So each missing edge is counted at most once.
\end{proof}

\begin{proposition}\label{prop:tri}
Let $\mathcal T$ be a triangulation of $P$ without new vertices, with $f_4$ simplices, $\even(\mathcal T)$ of them even. Then
\[
2\Delta(P)=\tfrac12(F-f_4)+\even(\mathcal T),\qquad d=\sum_{X\in\mathcal T}g(X).
\]
\end{proposition}
\begin{proof}
Orient all simplices of $\mathcal T$ like the space. The sum of their boundaries is $K$, since an inner tetrahedron appears twice with opposite orientations. So the $A_1$ add up to $A_1$ of $P$, and the $g$ to $d$. An inner tetrahedron is negative in exactly one of its two simplices. So the $\Delta(X)$ add up to $\Delta(P)+f_3'/2$, $f_3'$ the number of inner tetrahedra. By \eqref{eq:simplex}, $f_4+\frac12\even(\mathcal T)=\Delta(P)+\frac12f_3'$, and $5f_4=2f_3'+F$.
\end{proof}

\begin{corollary}\label{cor:odd}
\begin{enumerate}
\item[(i)] For every vertex $w$ the number of $t\in K$ without $w$ for which $w+t$ is even is $2\Delta(P)+2-m_w$.
\item[(ii)] If all edges are present, then $2\Delta(P)\ge V-3$, with equality exactly if all sets of five vertices are odd; one even set forces $2\Delta(P)\ge V-2$.
\end{enumerate}
\end{corollary}
\begin{proof}
(i) Triangulate $P$ from $w$: the simplices are $w+t$ for the $F-(2m_w-4)$ tetrahedra $t$ of $K$ without $w$. Use Proposition~\ref{prop:tri}.
(ii) Any five vertices $S$ can be reached by removing the others one after the other. By Corollary~\ref{cor:order} with all $i_k=0$ and \eqref{eq:simplex}, $2\Delta(P)=2+[S\text{ even}]+(V-5)+\sum\even_k\ge V-3+[S\text{ even}]$. If all sets of five vertices are odd, then $S$ is odd and all $\even_k$ are $0$.
\end{proof}

\begin{proposition}\label{prop:rules}
\begin{enumerate}
\item[(i)] If $C_v$ is replaced by $-C_v$, then $d$ becomes $d-w_v$.
\item[(ii)] $d(P)+q(P)\le d(Q_v)+q(Q_v)+q_v$ for every vertex $v$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) By (I2), $d-w_v$ is the sum of the signs of the tetrahedra $t$ of $K$ without $v$ whose cone contains $C_v$. For the new map let $u$ be near $C_v$, the negative of the new vector at $v$. A tetrahedron at $v$ has then a coordinate near $-1$ at $v$ and does not count. So the new degree is the same sum.
(ii) By (I4), $d(P)-d(Q_v)$ is at most the number $h$ of $T\in N_v$ with $\lambda_v(v+T)>0$. And $q(Q_v)=q(P)-q_v+h$.
\end{proof}

\begin{remark}[three further statements]\label{rem:onereader}
The following three statements are not used elsewhere.

(a) \emph{For every triangulation $\mathcal T$ of $P$ without new vertices, with $e'$ inner edges, $f_4=E-3V+6+2e'$ and $2\Delta(P)=V-3-e'+\even(\mathcal T)$.} The link of an inner edge is a $2$-sphere, that of a border edge a disc. Adding their Euler numbers over all edges, $3f_2-6f_3+10f_4=2e'+E$. With $V-(E+e')+f_2-f_3+f_4=1$, $2f_3=5f_4+F$ and $F=E-V$ this gives $f_4$; insert it in Proposition~\ref{prop:tri}.

(b) \emph{Let $m$ be the largest number of edges at a vertex. Then in the bounds \eqref{b1} to \eqref{b12} $|d|$ may be replaced by $|d|+(m-2)/8$, for $V\ge7$.} By Corollary~\ref{cor:odd}(i), $\Delta(P)\ge(m-2)/2$. In fact $4d=\sum w_v-A_1=\sum w_v+\frac12q-\Delta(P)$, and all six inequalities and \eqref{Fc} use the degree only through $4d\le\sum w_v+\frac12q$. So they hold with $4d+\Delta(P)$ in place of $4d$. For $-d$ use the mirror image. The leading constants do not change.

(c) \emph{Let the vertex $i$ of the cyclic polytope be the point $(\tau_i,\tau_i^2,\tau_i^3,\tau_i^4)$, $\tau_1<\dots<\tau_V$, and let $C_i=(-1)^i(1,\tau_i,\tau_i^2,\tau_i^3)$. Orient the space of $P$ so that the determinants of the vectors $(1,\text{point})$ of increasing five-tuples are positive, orient $\R^4$ by the determinant, and orient faces by the boundary rule. Then all sets of five vertices are odd, so $\Delta(P)=(V-3)/2$.} Let $X=\{i_0<\dots<i_4\}$ and $\sigma=i_0+\dots+i_4$. The four vectors without $i_k$ have a determinant of sign $(-1)^{\sigma-i_k}$ (Vandermonde), and the face without the $k$-th vertex has in $\partial X$ the sign $(-1)^k$ against the increasing order. The product of the five signs $(-1)^{\sigma+i_k+k}$ is $(-1)^{5\sigma+\sigma+10}=1$. So the number of negative $\lambda$ is even. The cyclic polytope is neighbourly and the map is in general position (all minors are Vandermonde determinants), so Corollary~\ref{cor:odd}(ii) applies.
\end{remark}

\section{What a family near \texorpdfstring{$\frac16$}{1/6} must look like}\label{sec:near}

By Corollary~\ref{cor:near} a sequence of polytopes and maps with $|d|/V^2\to\frac16$ has almost all edges, at least $(\frac16-o(1))V^2$ edges of degree $3$, at least $(\frac13-o(1))V^2$ edges of odd degree, and $o(V^2)$ edges of degree $4$ and of degree $6$. After a reflection it also has $o(V^2)$ negative tetrahedra. There are two further conditions.

\begin{proposition}\label{prop:exact}
Let $V\ge7$. For a pair $(v,T)$, $T\in N_v$, with $a$ positive triangles of $T$ seen from $C_v$, let $\defect(T)=2,0,1,2,0$ for $a=0,1,2,3,4$. Then
\begin{equation}\label{eq:exact}
12d=2V^2-7V-4M+I-\tfrac52q-3\Delta(P)-\sum_{(v,T)}\defect(T).
\end{equation}
If $12d=2V^2-12\,\eta V^2$, then $\Delta(\conv S)\le10\,\eta V^2$ for every set $S$ of at least five vertices of $P$.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:two}, $\defect=a-1-3c$. The sum of $a$ over all pairs is $4(2E-3V+I)-(2E-4V+2I+4q)$, the number of pairs is $2E-3V+I$, so
\[
3(4d+A_1)=3\sum c=4E-5V+I-4q-\sum\defect .
\]
Insert $A_1=\Delta(P)-q/2$ and $E=V(V-1)/2-M$. As $I\le3M$, every term behind $2V^2$ in \eqref{eq:exact} is $\le0$ when $-4M+I$ is taken together, and $-4M+I\le-M$. So $3\Delta(P)\le12\eta V^2$ and $M\le12\eta V^2$, and Corollary~\ref{cor:order} gives $2\Delta(\conv S)\le8\eta V^2+12\eta V^2$.
\end{proof}

So near $\frac16$ almost all pairs $(v,T)$ have $a=1$ or $a=4$, and $\Delta$ is small on every smaller polytope spanned by vertices of $P$.

\subsection*{Convexity must be used}
Theorem~\ref{thm:spheres} shows that triangulated $3$-spheres can have almost all edges, $V^2/6+O(V)$ edges of degree $3$ and $V^2/3+O(V)$ edges of odd degree at the same time (for fixed $n_0$ we have $V^225^{-t}=n_0^2$). So no argument that uses only ``$3$-sphere, almost all edges'' can show $E_3\le(\frac16-\varepsilon)V^2$ or $\Odd\le(\frac13-\varepsilon)V^2$, which by the table in Section~\ref{sec:proof} would give a constant below $\frac16$.
The edges of degree $6$ behave differently: the spheres of Theorem~\ref{thm:spheres} have $V^2/6+O(V)$ of them for fixed $n_0$ (Appendix~\ref{app:spheres}), while by Corollary~\ref{cor:near} a family of polytopes near $\frac16$ has only $o(V^2)$.
We do not claim that $V^2/6$ is the largest possible number of edges of degree $3$ in such spheres. For spheres with all edges and $V\ge6$ the proof of Proposition~\ref{prop:33} gives $E_3\le2F/3=V^2/3-V$; between $V^2/6$ and $V^2/3$ we know nothing. For simplicial $4$-polytopes with all edges and $V\ge7$ more is true: $E_3\le V(V-3)/4$ \cite[folder \texttt{n4-all-edges-below-one-sixth}, Theorem~51.2; read by AI only]{Rep}.
The proof of Theorem~\ref{thm:spheres} is in Appendix~\ref{app:spheres}. Three of the spheres, built by a program from the text of that proof and proved to be spheres one by one (Appendix~\ref{app:prov}), are:

\begin{center}
\begin{tabular}{rrrrrrrr}\toprule
$n_0,t$ & $V$ & tetrahedra & missing pairs & $E_3$ & $6E_3/V^2$ & $\Odd$ & $3\,\Odd/V^2$\\\midrule
$5,1$ & 25 & 265 & 10 & 89 & 0.854 & 180 & 0.864\\
$5,2$ & 125 & 7{,}565 & 60 & 2{,}510 & 0.964 & 5{,}044 & 0.968\\
$5,3$ & 625 & 194{,}065 & 310 & 64{,}611 & 0.992 & 129{,}368 & 0.994\\\bottomrule
\end{tabular}
\end{center}

\noindent ($E_3$ and $\Odd$ depend a little on free choices in the construction.)

Nevo, Santos and Wilson build $3$-spheres with $5n+1$ vertices and at least $4n^2-o(n^2)$ double pyramids \cite[Theorem~4.15]{NSW}. If each is cut into three tetrahedra, this gives about $4n^2$, that is $0.16\,V^2$, edges of degree $3$. Their spheres miss the edges among the new vertices, about $n^2/2$ pairs or $4$ percent of all pairs (our count). For simplicial $4$-polytopes their Corollary~4.9 gives order $n^{3/2}$ edges of degree $3$; whether convex polytopes can have order $n^2$ is not answered there, and we do not answer it either.
We found no paper with $3$-spheres that have almost all edges and a quadratic number of edges of degree $3$, and no upper bound for this number; MathSciNet and zbMATH were not searched. Near by are Brady, McCammond and Meier \cite{BMM} (every closed orientable $3$-manifold has a triangulation with all edge degrees $4$, $5$ or $6$) and \cite{NZ}.

\section{All edges present: a constant below \texorpdfstring{$\frac16$}{1/6}}\label{sec:below}

This section describes the proof of Theorem~\ref{thm:below}. The price formula (Proposition~\ref{prop:price}) and Corollary~\ref{cor:few} are proved in full. \emph{The rest is an outline.} The complete proof, with its lists of numbers and its programs, is public \cite[folder \texttt{n4-all-edges-below-one-sixth}, section~4]{Rep}, and it is machine-checked; the last paragraph says who has checked what. We write
\[
\varepsilon_0=\frac{523987}{20000000}\qquad\text{and}\qquad \varepsilon_1=\frac{\varepsilon_0}{840}=3.118\ldots\cdot10^{-5}.
\]
In this section $M=0$, and from Subsection~\ref{sub:stars} on $p$, $q$ are vertices.

\subsection{What a map near \texorpdfstring{$\frac16$}{1/6} has to pay}
Let $T$ be a set of four vertices and $v$ a vertex not in $T$. The \emph{level} of $(T,v)$ is the number of vertices of $P$ that lie on the side of $v$ of the hyperplane of $T$, with $v$ included. So the level is $1$ exactly if $T\in N_v$. Even sets of five vertices are defined in Section~\ref{sub:oneless}. Put
\[
\pi(L)=\frac{24}{L(L+1)(L+2)(L+3)(L+4)},\qquad \pi(1)=\tfrac15,\quad\pi(2)=\tfrac1{30},\quad\pi(3)=\tfrac1{105}.
\]

\begin{proposition}[price formula]\label{prop:price}
Let $M=0$ and $V\ge7$. For every vertex map in general position
\[
2V^2-12d=\tfrac{17}2V-\tfrac92+\tfrac52q+\sum_{(v,T),\,T\in N_v}\defect(T)+\tfrac32\sum_{(T,v)}\pi(\text{level of }(T,v)),
\]
where the last sum is over all pairs $(T,v)$ of any level for which $T\cup\{v\}$ is even, and $\defect$ is as in Proposition~\ref{prop:exact}.
\end{proposition}
\begin{proof}
Put the vertices in a random order $v_1,\dots,v_V$ and let $P_k$ be the convex hull of the first $k$ of them. Every two vertices of $P_k$ are joined by an edge of $P_k$. By \eqref{eq:simplex}, $2\Delta(P_5)=2+[P_5\text{ is even}]$, and by Proposition~\ref{prop:less}, $2\Delta(P_k)-2\Delta(P_{k-1})=1+\even_k$ for $k\ge6$, where $\even_k$ is the number of even sets $\{v_k\}\cup T$ with $T$ in the hole of $P_k$ at $v_k$. So $2\Delta(P)=V-3$ plus the number of the even pairs $(T,v)$ that are \emph{counted}, that is, for which the four vertices of $T$ come before $v$ in the order and $v$ comes before all other vertices on its side of the hyperplane of $T$. (For $k=5$ this is the pair of $v_5$ and the first four.) A pair of level $L$ is counted with probability $4!\,(L-1)!/(L+4)!=\pi(L)$. The left side does not depend on the order. So $2\Delta(P)=V-3+\sum\pi(\text{level})$, summed over the even pairs. Insert this in \eqref{eq:exact} with $M=I=0$.
\end{proof}

All terms on the right that depend on the map are $\ge0$. So for $M=0$ we have $12|d|\le2V^2-\frac{17}2V+\frac92$, and for a constant below $\frac16$ one has to show that order $V^2$ is always paid. A negative tetrahedron costs $\frac52$; an even pair costs $\frac3{10}$ at level $1$, $\frac1{20}$ at level $2$ and $\frac1{70}$ at level $3$; and a pair $(v,T)$ costs $\defect(T)$ in addition.

\subsection{Stars}\label{sub:stars}
Let $pq$ be an edge of degree $k\ge4$. By Proposition~\ref{prop:stack} the fans of $(p,q)$ and of $(q,p)$ give two triangulations of the link polygon without common diagonal, and together they bound a ball $W$ of $k-3$ tetrahedra that are glued in the form of a tree. The tetrahedra of $W$ are the sets of four link vertices with exactly $p$ and $q$ beyond them. The two fans together with $W$ form the \emph{star} of $pq$. For $k=3$ there is no star.

Consider the five signs $\lambda_y(v+T)$ of a pair $(v,T)$ with $T\in N_v$. The pair is \emph{clean} if all five are positive, or if exactly one is positive, it belongs to a vertex of $T$, and the three triangles of $T$ that are negative seen from $C_v$ are inner triangles. A pair is seen in the stars of the edges $vt$, $t\in T$, of degree at least $4$, so in at most four stars. In each of them it is a triangle of a fan, and for a clean pair there are ten kinds of such triangles, given by the pattern of the signs, by the number of inner sides, and by whether the tetrahedron formed by $v$ and the triangle $T\setminus\{t\}$ belongs to $K$.

\subsection{Weights and charges}
There are $15$ rational numbers: a weight for each of the ten kinds, one weight for all fan triangles that are not clean, a number $c_0$, and three numbers $\alpha,\beta',\gamma$ that distribute the counts of \eqref{ea}, \eqref{eb} and \eqref{ed}. They are printed in \cite{Rep}. All weights, charges and prices of patterns are in units of $\frac1{70}$. For a star let
\[
G(pq)=-c_0+(\text{sum of the weights of its fan triangles})+(\text{charges}),
\]
where the charges are fixed amounts for certain violations of the sign rules that the star shows: a negative tetrahedron of $K$, a pair $(v,T)$ with another sign pattern, and an even pair of level $2$ or $3$, always with all vertices among $p$, $q$ and the link vertices. The numbers satisfy a finite list of linear inequalities. They say that what one pair $(v,T)$ gives to the at most four stars in which it is seen is covered by its share of the counts and by its price in Proposition~\ref{prop:price}. The charges for one violation, added over all stars, are never more than what it pays there; for this one uses that the vertex links are planar, so that one negative tetrahedron is charged in at most four stars. Adding up gives:
\begin{equation}\label{eq:star}
\text{if }V\ge7\text{ and }G(pq)\ge0\text{ for every star, then }70\,(2V^2-12d)\ge\varepsilon_0V^2,\text{ that is, }d\le\bigl(\tfrac16-\varepsilon_1\bigr)V^2 .
\end{equation}

\subsection{The finite part}
It remains to show $G\ge0$ for stars of every degree $k\ge4$. Give each tetrahedron of $W$ a \emph{label}: the kinds of its clean fan triangles, which of its sides are sides of the link polygon, and the signs at its inner sides and faces. Some labels are \emph{excluded}: by the Grassmann--Pl\"ucker relations they force an even pair of level $2$ at this tetrahedron, and so a charge of at least $3$. There is a list of $114$ \emph{patterns}: connected parts of a tree $W$ on $5$ to $9$ link vertices, with parts of the labels, each with a price $1$, $2$ or $3$ ($104$, $6$ and $4$ patterns).
\begin{enumerate}
\item[(a)] If a pattern occurs in a star and all fan triangles at its tetrahedra are clean, then the charges on it add up to at least its price. For each pattern this is a statement about the signs of determinants of a bounded number of points and vectors. It uses the three-term Grassmann--Pl\"ucker relations for both, the fact that any six vertices split three against three (all edges are present), and the cyclic order of the link. It was decided by a satisfiability solver.
\item[(b)] For every labelled tree, of any size, in which, among the tetrahedra whose fan triangles are all clean, no pattern occurs with charges below its price and no excluded label with a charge below $3$, $G\ge0$. As $W$ is a tree, this is a finite computation (dynamic programming), although $k$ is not bounded. The least value over all these trees is $2515\cdot10^{-7}$, for a tree with two tetrahedra ($k=5$).
\end{enumerate}
With \eqref{eq:star} for the map and for its mirror image this proves Theorem~\ref{thm:below} for $V\ge7$. It proves the bound even with $\varepsilon_1$ in place of $3.11\cdot10^{-5}$. For $V\le18{,}702$ the bound with $\varepsilon_1$ is weaker than \eqref{b1}; so it holds for $V=5,6$ too (Proposition~\ref{prop:small}).

The weights were found by a linear program for this one list of patterns; we have no reason to think that the gain is the best possible.

\subsection{A few missing edges}
\begin{corollary}\label{cor:few}
Let $P$ be a simplicial $4$-polytope with $V$ vertices, and let $t\le V-5$ vertices be enough to meet every missing edge. Then for every vertex map $|d|\le(\frac16-\varepsilon_1)V^2+2tV$.
\end{corollary}
\begin{proof}
By general position all smaller polytopes below are simplicial. Remove the $t$ vertices one after the other. An edge between two remaining vertices stays an edge, so in the last polytope, with $V-t\ge5$ vertices, all edges are present, and the bound with $\varepsilon_1$ holds for it. By (I4) of Proposition~\ref{prop:ids} the removal of $v$ changes the degree by at most the number of tetrahedra in the hole, which by \eqref{ea} is at most $V-4+i_v$. (Both hold for polytopes with at least six vertices.) A missing edge is counted in at most one of these $i_v$, because it stays an edge once it has appeared. So the $i_v$ add up to at most $M\le tV$, and $|d|\le(\frac16-\varepsilon_1)(V-t)^2+t(V-4)+tV$.
\end{proof}
So a fixed number of missing edges does not matter for large $V$. If $M\ge cV^2$ with $c>0$, then \eqref{b1} gives $|d|\le(\frac16-\frac c{12})V^2$. Between these two cases we have no constant below $\frac16$, and so none for all simplicial $4$-polytopes.

\subsection*{What has been checked}
Theorem~\ref{thm:below} has been checked in Lean~4 for $V\ge7$, for polytopes and maps in general position and with the degree defined as in Section~\ref{sec:lean} (theorem \texttt{priced\_bound2} in \texttt{Priced2/FinalQ.lean}). All steps are included: the price formula, the counts, the charges, the statement (a) for all $114$ patterns and all excluded labels, and the statement (b) for the stars of real polytopes. The solver and the programs are not trusted there; the finite computations are done by the Lean kernel. No assumption besides the three standard axioms is left.
On paper one AI reader derived the proof again and wrote programs of its own from the text; one identity behind the price formula it only tested on numbers, and other readers derived it. Two further sets of programs, written by other readers for an earlier set of numbers, were run again on these numbers and agree. The solver answers of (a) on paper have no stored proof certificates; the Lean proof does not use them. A further reader compared the final Lean statement, all weights and all patterns with the text and found the same theorem; it did not compile the many generated files again. No human has checked the proof or the definitions of the Lean files.

Two weaker constants were proved first, $1.4\cdot10^{-14}$ by another end of the proof and $1.54\cdot10^{-5}$ with another set of numbers; both are in \cite{Rep} and both are also checked in Lean.

\section{Totally sewn polytopes}\label{sec:sewn}

In this section and in Appendix~\ref{app:gale} the letters $p$, $q$ also denote vertices. $K$ is a closed triangulated $3$-manifold (a simplicial complex) with $V$ vertices and $F$ tetrahedra. The degree $\deg(e)$ of an edge is the length of the cycle $\lk(e)$, and
\[
\beta(K)=\text{number of edges of degree different from }4 .
\]
$K$ is \emph{neighbourly} if every two vertices are joined. Then, for a sphere, $F=V(V-3)/2$ and $\deg(e)\le V-2$; the edge $e$ is \emph{universal} if $\deg(e)=V-2$, that is, if $\lk(e)$ passes through all other vertices.

\subsection{Sewing}
Let $pq$ be a universal edge of a neighbourly $3$-sphere $K$ with $n\ge5$ vertices, $pquv$ a tetrahedron at $pq$ (the \emph{kept} one), and $\Pi$ the path $\lk(pq)$ without the edge $uv$. We write $A*B$ for a join. The \emph{sewing step} removes the tetrahedra $pq*\Pi$ and puts in $x*\bd(pq*\Pi)$, where $x$ is a new vertex.
For polytopes $x$ is placed beyond the facets at $pq$ other than $pquv$ and beneath all other facets. Such a point always exists, and the new polytope is again neighbourly (Shemer \cite[Lemma~4.4 and Theorem~4.6]{She}).
A $4$-polytope is \emph{totally sewn} if its boundary arises from that of the $4$-simplex by such steps, with any universal edge and any tetrahedron at it in every step. This is Shemer's sense. (Padrol \cite{Pad} calls a class ``totally sewn'' that allows fewer choices.)

What happens to the universal edges in one step is known: that $xp$, $xq$ become universal and $pq$ stops being universal is part of Shemer's Theorem~4.6; which old universal edges survive follows from his Lemma~4.7 and is written out by Trelford and Vigh \cite[Lemma~5.2, Theorem~5.4]{TV}. (We quote Shemer's numbering from \cite{Pad} and \cite{TV}.) We include the short proof for dimension $4$. The counts of edge degrees below we have not found in the literature.

\begin{theorem}\label{thm:beta}
Every totally sewn $4$-polytope with $V\ge6$ vertices has $\beta\le8V-35$.
\end{theorem}
\begin{proof}
\emph{One step $n\to n+1$, $n\ge7$.} Write $\Pi=(u=y_1,y_2,\dots,y_{n-2}=v)$; as $n-2\ge5$, the vertices $u$, $y_2$, $y_{n-3}$, $v$ are different. The boundary of $pq*\Pi$ consists of $pww'$, $qww'$ ($ww'$ an edge of $\Pi$), $pqu$, $pqv$. Counting tetrahedra:
\begin{enumerate}
\item[(1)] new edges: $\deg(xp)=\deg(xq)=n-1$; $\deg(xu)=\deg(xv)=3$; $\deg(xw)=4$ for the inner vertices $w$ of $\Pi$;
\item[(2)] old edges: $pq$ drops from $n-2$ to $3$; $pu,pv,qu,qv$ and every edge of $\Pi$ gain $1$; all others keep their degree ($pw$ with $w$ inside $\Pi$ loses $2$ and gains $2$, and so does $qw$; $uv$ is not touched).
\end{enumerate}

\emph{Universal edges.} An edge of the new complex $K'$ is universal if and only if its degree is $n-1$. An old edge that was not universal had degree $\le n-3$ and has now degree $\le n-2$. So the universal edges of $K'$ are $xp$, $xq$ and those old universal edges that gained $1$; these lie among $pu,pv,qu,qv$ and the edges of $\Pi$.

\emph{The set $\cC$.} Let $\cS(K)$ be the union of the edge sets of $\lk(e)$ over all universal $e$, and $\cC(K)=\{\text{edges of degree not }4\}\cup\cS(K)$. For $n\ge7$ universal edges have degree $n-2\ge5$, so they lie in $\cC(K)$.

\emph{Claim: $\cC(K')$ has at most $8$ edges that are not in $\cC(K)$.}
The links of the new universal edges are $\lk(xp)=\Pi+uq+qv$ and $\lk(xq)=\Pi+up+pv$. For the surviving ones: for $e$ in $\Pi$ the edge $pq$ of $\lk(e)$ is replaced by $px$, $xq$; in $\lk(pu)$ the edge $qy_2$ is replaced by $qx$, $xy_2$; in $\lk(qu)$ the edge $py_2$ by $px$, $xy_2$; the same at $v$ with $y_{n-3}$. As $\Pi$ is part of $\lk(pq)$, it lies in $\cS(K)$. So $\cS(K')\setminus\cS(K)$ is contained in $\{up,uq,vp,vq,xp,xq,xy_2,xy_{n-3}\}$, and $xy_2$ occurs only if $up$ or $uq$ is universal in $K$, $xy_{n-3}$ only if $vp$ or $vq$ is.
Old edges whose degree changes are $pq$ (universal in $K$, so in $\cC(K)$), the edges of $\Pi$ (in $\cS(K)$), $up$, $uq$, $vp$, $vq$. New edges of degree not $4$ are $xp$, $xq$, $xu$, $xv$. So
\[
\cC(K')\setminus\cC(K)\subseteq\{xp,xq,xu,xv\}\cup\{up,uq,xy_2\}\cup\{vp,vq,xy_{n-3}\}.
\]
If $xy_2$ occurs, then $up$ or $uq$ is universal in $K$, so it is in $\cC(K)$ already. Hence each of the last two groups gives at most $2$ new edges. The total is $4+2+2=8$.

\emph{End.} A polytope with $7$ vertices has $21$ edges, so $|\cC|\le21$, and $\beta\le|\cC|\le21+8(V-7)=8V-35$ for $V\ge7$. For $V=6$ the only neighbourly polytope has the boundary of a triangle joined with the boundary of a triangle as its boundary, with $\beta=6\le13$.
\end{proof}

\begin{remark}\label{rem:beta}
(a) No convexity is used: for every neighbourly $3$-sphere $K_m$ with $m\ge7$ vertices as a start, $\beta(K_V)\le|\cC(K_m)|+8(V-m)$.

(b) (Computer-assisted.) $\beta\le8V-44$ for all $V\ge10$, because the $287$ totally sewn combinatorial types with $10$ vertices all have $|\cC|\le36$. The enumeration was done by two programs written separately, with the same numbers of types $1,1,3,18,287$ for $V=6,\dots,10$.
\end{remark}

\subsection{Gale-sewn polytopes}
Padrol \cite{Pad} constructs many neighbourly polytopes by double extensions of Gale dual configurations (his Construction~D). We call the simplicial polytopes obtained in this way \emph{Gale-sewn}; the definition in dimension $4$ is recalled in Appendix~\ref{app:gale}, where we prove:

\begin{proposition}\label{prop:gale}
Every Gale-sewn $4$-polytope is totally sewn.
\end{proposition}
The converse is false: with $10$ vertices there are $227$ Gale-sewn types (Miyata and Padrol \cite{MP}) and $287$ totally sewn ones. We have not found Proposition~\ref{prop:gale} in the literature.

\subsection{The degree}
The following bound holds for all closed oriented triangulated $3$-manifolds. Its proof, in Appendix~\ref{app:grid}, compares the manifold locally with a square grid and uses the theorem of \cite{P2} on two polygons.

\begin{theorem}\label{thm:grid}
Let $K$ be a closed oriented triangulated $3$-manifold with $V$ vertices and $F$ tetrahedra, $\beta=\beta(K)$, and let a vertex map to $\R^4$ that avoids $0$ have degree $d$. Then
\begin{enumerate}
\item[(i)] $|d|\le\dfrac F4+\dfrac{6F}m+9m^2V+126\,m^2\beta$ for every integer $m\ge1$;
\item[(ii)] $|d|\le\dfrac F4+1260\,\sqrt{F\,(V+\beta)}$.
\end{enumerate}
\end{theorem}

\begin{theorem}\label{thm:sewn}
For every totally sewn $4$-polytope with $V$ vertices (so for every Gale-sewn one) and every vertex map,
\[
|d|\le\frac{V^2}8+42\,V^{5/3}\qquad\text{and}\qquad|d|\le\frac{V^2}8+2531\,V^{3/2}.
\]
The constant $\frac18$ is best possible in this class.
\end{theorem}
\begin{proof}
For $V=5$, $|d|\le1$. Let $V\ge6$. Then $F=V(V-3)/2$ and $\beta\le8V$ by Theorem~\ref{thm:beta}.

First bound: use Theorem~\ref{thm:grid}(i) with $m$ the smallest integer $\ge y=(V/678)^{1/3}$. Then $6F/m\le3V^2/y<26.4\,V^{5/3}$ and $9m^2V+126m^2\beta\le1017\,m^2V\le13.2\,(1+1/y)^2V^{5/3}$. If $V^{1/3}\le112$ the claim is trivial, since $|d|\le F<V^2/2$; otherwise $y>12.7$ and the sum is below $42\,V^{5/3}$.

Second bound: we use the notation and the last inequality of the proof of Theorem~\ref{thm:grid}(ii),
\[
|d|\le\tfrac F4+5\sqrt{8N^*|\cG|}+\tfrac18(20c_0+8c).
\]
Now $c\le12\beta\le96V$ and $2c_0+c_1\le4V+44\beta\le356V$, so $N^*=24c+16c_1\le8000V$ and $|\cG|\le8F+16c_0\le4V^2+2848V$. The root term is at most $2529.9\,V^{3/2}(1+712/V)^{1/2}$, the rest at most $541V$. If $V^{1/2}\le6749$ the claim is trivial; otherwise the sum is below $2531\,V^{3/2}$.

Cyclic polytopes are totally sewn: to insert a vertex $x$ between the neighbours $p$ and $q$ on the moment curve is a sewing step at the universal edge $pq$ that keeps the tetrahedron of $p,q$ and their other neighbours. They have vertex maps of degree $\binom{\lfloor(V-1)/2\rfloor}2$ \cite[Theorem~4.1]{P2}.
\end{proof}
Both bounds say something only for very large $V$: $V^2/8+42V^{5/3}$ is below $V^2/6$ from about $V=10^9$ on.

\section{A condition for the constant \texorpdfstring{$\frac18$}{1/8}}\label{sec:cond}

For a closed triangulated $3$-manifold $K$ and $D\ge4$ let $\TD$ be the number of triangles of $K$ whose three edges all have degree smaller than $D$. A family of triangles is \emph{edge-disjoint} if no two of its members have a common edge; let $\nu(K)$ be the largest number of members of such a family in $K$.
Let $L(n)$ be the largest value of $\nu$ over the boundaries of all simplicial $4$-polytopes with at most $n$ vertices.
Counting the pairs of vertices in the triangles gives $L(n)\le n(n-1)/6$.

\begin{lemma}\label{lem:lowtri}
For every closed triangulated $3$-manifold (orientable or not) and $D\ge4$:
\begin{enumerate}
\item[(i)] $\beta\le27\,\TD+990\,F/D$;
\item[(ii)] $\TD\le(3D-5)\,\nu(K)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Call an edge \emph{high} if its degree is at least $D$, otherwise \emph{low}; let $H$ be the set of high edges. The sum of all degrees is $6F$, so $|H|\le6F/D$.
A triangle with at least two high edges has a vertex $v$ with two high edges $va$, $vb$, and then $ab$ is an edge of $\lk(v)$ between two of the $h_v$ high neighbours of $v$. The link is a planar graph, so there are at most $3h_v$ of these, and $\sum3h_v=6|H|\le36F/D$.
Call a triangle \emph{regular} if it has exactly one high edge, and a tetrahedron regular if its four triangles are regular. There are at most $\TD+36F/D$ irregular triangles.
Let $B$ consist of $H$ and all edges of irregular tetrahedra. Each irregular triangle lies in two tetrahedra, whose union has $9$ edges. So $|B|\le6F/D+9\TD+324F/D=9\TD+330F/D$.

Let $xb$ be an edge not in $B$, and $y$ a vertex of $\lk(xb)$. The triangle $xby$ is regular and $xb$ is low, so exactly one of $xy$, $by$ is high; give $y$ the label $x$ or $b$. Let $y,y'$ be neighbours on $\lk(xb)$. If both had label $x$, the triangle $xyy'$ of the regular tetrahedron $xbyy'$ would have two high edges; the same for $b$. So the labels alternate round the cycle, and $\deg(xb)$ is even.
A regular tetrahedron has exactly two high edges, opposite to each other, so it has at most four edges outside $B$, and every tetrahedron with an edge outside $B$ is regular. Hence the sum of $\deg(e)$ over the at least $E-|B|$ edges $e\notin B$ is at most $4F$, and the sum of $\deg(e)-4$ over them is at most $4F-4E+4|B|<4|B|$. These degrees are even and at least $3$, so each term is $0$ or at least $2$: fewer than $2|B|$ edges outside $B$ have degree not $4$. With $B$ itself, $\beta\le3|B|$.

(ii) Take a largest edge-disjoint family among the triangles that are counted in $\TD$. Every such triangle has a common edge with a member or is a member. Each edge of a member lies in at most $D-1$ triangles. So $\TD\le(1+3(D-2))\,\nu(K)$.
\end{proof}

\begin{theorem}\label{thm:cond}
\begin{enumerate}
\item[(i)] For every simplicial $4$-polytope with $V$ vertices, every vertex map and all integers $m\ge1$, $D\ge4$,
\[
|d|\le\frac F4+\frac{3V^2}m+9m^2V+126\,m^2\Bigl(27\,(3D-5)\,L(V)+\frac{495\,V^2}D\Bigr).
\]
\item[(ii)] If $L(n)=o(n^2)$, then $c^*=\frac18$, and $\frac18$ is the limit of $\max|d|/V^2$ as $V\to\infty$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) Insert Lemma~\ref{lem:lowtri} in Theorem~\ref{thm:grid}(i) and use $F\le V^2/2$.
(ii) Given $\varepsilon>0$ choose $m$ with $3/m<\varepsilon/4$, then $D$ with $126\cdot495\,m^2/D<\varepsilon/4$, then $V_0$ such that for $V\ge V_0$ both $9m^2/V<\varepsilon/4$ and $126\cdot27\,(3D-5)\,m^2L(V)/V^2<\varepsilon/4$. As $F/4<V^2/8$, $|d|\le(\frac18+\varepsilon)V^2$ for $V\ge V_0$. The lower bound is given by the cyclic polytopes, $\max|d|\ge\binom{\lfloor(V-1)/2\rfloor}2$.
\end{proof}

We do not know whether $L(n)=o(n^2)$.
A longer discussion of this question, with equivalent forms and partial results, is in \cite[folder \texttt{n4-one-sixth-all-shapes}, section~5]{Rep}.
In Lean the implication is checked in the following form (Section~\ref{sec:lean}). Take finite sets of vectors in $\R^5$ in general position, that is, any five independent and all in one open half-space (one should think of the vectors $(1,x)$, $x$ a vertex; vectors that are not vertices are allowed). Let (2C) be the statement that, in such sets of at most $n$ vectors that consist of a part $A$ near $e_1$ and a part $B$ near $e_2$, every edge-disjoint family of faces $\{a,a',b\}$ with $a,a'\in A$, $b\in B$ has $o(n^2)$ members, for some neighbourhoods of $e_1$ and $e_2$. Checked are: (2C) holds if and only if the largest edge-disjoint families of faces in all such sets of at most $n$ vectors have $o(n^2)$ members; the inequality in (i); and that (2C) implies $c^*=\frac18$. (2C) itself is open, and Lean says nothing about whether it is true.

\subsection*{Triangles in space}
The faces of a simplicial $4$-polytope with $n$ vertices can be seen as triangles in $\R^3$, by a Schlegel diagram. In an edge-disjoint family any two of these triangles are disjoint or meet in one common vertex. The largest number of such \emph{almost disjoint} triangles on $n$ points of $\R^3$ was asked for by Kalai and by Ziegler; K\'arolyi and Solymosi \cite{KS} found order $n^{3/2}$, and it was conjectured to be $o(n^2)$, which would have implied $L(n)=o(n^2)$. Pak \cite{Pak} has recently disproved this conjecture (preprint of December 23, 2026): there are at least $\lfloor(n^2+3)/12\rfloor$ such triangles for suitable points; see his paper for the history of the question.
Pak's triangles are not claimed to be faces of a convex $4$-polytope, so his result does not decide whether $L(n)=o(n^2)$. But it shows that a proof has to use convexity in $\R^4$ and not only that the triangles are almost disjoint.
A stronger kind of example exists, with a smaller constant: from Pak's points one can build triangulated $3$-spheres with $n=3m$ vertices that are realised by complete simplicial fans in $\R^4$ and have $\lfloor n^2/18\rfloor$ pairwise edge-disjoint triangles \cite{SS}. (The stripes used there are the method of \cite{NSW}; the statement has been read by AI only and is checked in Lean.) So it is not enough either to use only that the boundary complex is realised by a complete simplicial fan.

\subsection*{Where the condition is known}
\begin{proposition}\label{prop:edgedisj}
On every closed triangulated $3$-manifold (orientable or not):
\begin{enumerate}
\item[(i)] at most $4V+50\beta$ triangles have three edges of degree $4$;
\item[(ii)] $\TD\le(D+49)\beta+4V$;
\item[(iii)] $\nu(K)\le51\beta+4V$.
\end{enumerate}
So for closed triangulated $3$-manifolds with $V\to\infty$, $\beta=o(V^2)$ if and only if $\nu=o(V^2)$. On totally sewn $4$-polytopes $\nu$ is at most linear in $V$.
\end{proposition}
\begin{proof}
Let $b_t$ be the number of edges of degree not $4$ in a tetrahedron $t$; let $c_0,c_1$ be the numbers of tetrahedra with $b_t=0,1$, and $c$ the number of tetrahedra with two edges of degree not $4$ at one vertex. By Lemma~\ref{lem:flags} in Appendix~\ref{app:grid}, $c\le12\beta$ and $2c_0+c_1\le4V+44\beta$.
(i) Each such triangle lies in two tetrahedra. A tetrahedron contains $4$ such triangles if $b_t=0$ and $2$ if $b_t=1$. If $b_t\ge2$ and it contains one, its edges of degree not $4$ all meet in the fourth vertex, so it is counted in $c$ and contains only one. So twice the number is at most $4c_0+2c_1+c\le2(4V+44\beta)+12\beta$.
(ii) An edge of degree $s<D$, $s\ne4$, lies in $s\le D-1$ triangles.
(iii) Every member of an edge-disjoint family outside (i) contains an edge of degree not $4$, and different members contain different ones.
The equivalence: one direction is (iii). For the other, Lemma~\ref{lem:lowtri} gives $\beta\le27(3D-5)\nu+990F/D$ with $F\le V^2/2$; let $V$, then $D$, go to infinity. The last statement follows from (iii) and Theorem~\ref{thm:beta}.
\end{proof}

\section{What is machine-checked}\label{sec:lean}
The Lean files are public \cite[folder \texttt{lean-n4-all-shapes}]{Rep}. They use Lean~4 (version 4.37.1) with Mathlib v4.37.1, and no axioms besides the three standard ones of Lean (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}).

\emph{Bounds by edge numbers} (folder \texttt{LeanShapes}).
The bounds \eqref{b1} to \eqref{b9} (for $V\ge5$), the six inequalities of Proposition~\ref{prop:rows}, Proposition~\ref{prop:best}, Proposition~\ref{prop:closed} (there $E=F+V$ is a hypothesis), and Corollary~\ref{cor:near} without its statements on $\min(p,q)$ and $E_6$ have been checked for polytopes and vertex maps in general position, with the degree defined as a signed count at a general point.
For polytopes in which all pairs of vertices are edges, the bound \eqref{b12} (for $V\ge5$) and the inequality \eqref{Fc} have also been checked, under the same conditions.

\emph{All edges present} (folder \texttt{Priced2}, which uses \texttt{Priced} and \texttt{BelowSixth}). Theorem~\ref{thm:below} for $V\ge7$, under the same conditions; see the end of Section~\ref{sec:below}.

\emph{The constants} (folder \texttt{LeanShapes}). $\frac18\le c^*\le\frac16$; the inequalities for one pair of polygons used in Appendix~\ref{app:grid}; Theorem~\ref{thm:grid}(i) and Lemma~\ref{lem:lowtri} for finite sets of tetrahedra in which every triangle lies in exactly two tetrahedra and all vertex links are planar; the inequality of Theorem~\ref{thm:cond}(i); and the implication from (2C) to $c^*=\frac18$ in the form stated in Section~\ref{sec:cond}.

Three facts are quoted, not checked: that this count is the topological degree; that polytopes and maps can be moved into general position without changing the facets or the degree; and Bihan's passage from systems of equations to vertex maps.

The Lean files were written by an AI (Claude). For the files in \texttt{LeanShapes} at least one other AI instance read every definition used in the final statements, compiled the files again, replayed them with Lean's separate checker, and tested the statements on concrete polytopes. For Theorem~\ref{thm:below} a further instance read the final statement and its definitions, not the files behind it. No human has checked the definitions yet.

Not in Lean are: the bounds \eqref{b10} and \eqref{b11}, Lemma~\ref{lem:nine}, Proposition~\ref{prop:stack} (except for the parts used for Theorem~\ref{thm:below}), everything in Sections~\ref{sec:identities} and \ref{sec:near} (except that a summed form of (I1) occurs, and that \eqref{eq:exact} for $M=0$, the price formula and the bound $E_3\le V^2/3-V$ occur in the files for Theorem~\ref{thm:below}), Corollary~\ref{cor:few}, Theorem~\ref{thm:spheres}, and everything on sewn polytopes, including Theorem~\ref{thm:grid}(ii).

\section{Open questions}

\begin{question}
Is $c^*=\frac18$? Is $c^*<\frac16$?
\end{question}
By Proposition~\ref{prop:best} and the remark after the proof of Theorem~\ref{thm:six}, the inequalities of Theorems~\ref{thm:main} and \ref{thm:six} alone do not lower the constant $\frac16$. By Theorem~\ref{thm:below} all but finitely many polytopes of a family that reaches $\frac16$ have missing edges; by \eqref{b1} only $o(V^2)$ edges are missing, and by Corollary~\ref{cor:few} they cannot all be met by $10^{-5}V$ vertices.

\begin{question}
Is there an $\varepsilon>0$ such that simplicial $4$-polytopes with $M=o(V^2)$ have at most $(\frac16-\varepsilon+o(1))V^2$ edges of degree $3$, or at most $(\frac13-\varepsilon+o(1))V^2$ edges of odd degree?
\end{question}
Either would give $c^*<\frac16$. By Theorem~\ref{thm:spheres} a proof must use more than that the boundary is a triangulated $3$-sphere with almost all edges.

\begin{question}
Is $L(n)=o(n^2)$? That is, is the number of pairwise edge-disjoint triangular faces of a simplicial $4$-polytope with $n$ vertices $o(n^2)$?
\end{question}
By Theorem~\ref{thm:cond} a positive answer gives $c^*=\frac18$. We do not know whether a negative answer would say anything about $c^*$.

\appendix

\section{Proof of Theorem~\ref{thm:spheres}}\label{app:spheres}
All spheres and balls below are PL. The main step goes from $n$ to $5n$ vertices.

\subsection*{Input}
A sphere $S'$ with $n\ge5$ vertices, a vertex $x'$ joined to all others, and a closed path $G$ of edges in the link of $x'$ that visits each of the other $n-1$ vertices once.
\emph{Start:} $S'$ is the boundary of the cyclic polytope $C(n_0,4)$ with vertices $0,\dots,n_0-1$, $x'=0$, $G=1,2,\dots,n_0-1$. ($\{0,j,j+1\}$ and $\{0,n_0-1,1\}$ are triangles.)

\subsection*{\textup{(a)} Stripes}
(After Nevo, Santos and Wilson \cite[Section~4.3]{NSW}.) Let $m=4n$; the vertices are $0,\dots,m-1$, numbers mod $m$. The tetrahedra of the boundary of $C(m,4)$ are the sets $\{i,i+1,j,j+1\}$ with four different members. We call this one the \emph{square} $(i,j)$ and $i+j$ its \emph{sum}; the sum is well defined mod $m$. For $k$ mod $n$ let $B_k$ be the set of the squares with sum $4k-2$, $4k-1$, $4k$ or $4k+1$. Every tetrahedron is in exactly one $B_k$.

\emph{Claim 1. $B_k$ is a $3$-ball, and all $m$ vertices lie on its border.}
Adding $2$ to every vertex number adds $4$ to every sum, so take $k=0$. The squares $(i,j)$ with $i\in[1,2n-1]$, $j\in[2n+1,4n-1]$ and sum in $\{4n-2,\dots,4n+1\}$ lie in the join of the paths $1,\dots,2n$ and $2n+1,\dots,4n$. In every row and column they form an interval, and they are connected. By \cite[Lemma~4.1(3)]{NSW} they form a ball $B'$. The join is a triangulation of the hull of two skew segments with all vertices on the surface; so all vertices of $B'$, and these are all $m$ vertices, lie on the border of $B'$. The squares of $B_0$ that are not in $B'$ are $t'=\{-2,-1,0,1\}$ and $t''=\{2n-2,2n-1,2n,2n+1\}$. The faces $\{-2,-1,1\}$ and $\{-1,0,1\}$ of $t'$ lie in the squares $\{-2,-1,1,2\}$ and $\{-1,0,1,2\}$ of $B'$. The other two faces lie in $\{-3,-2,-1,0\}$ (sum $-4$) and $\{-3,-2,0,1\}$ (sum $-3$), which are not in $B_0$, and the remaining edge $\{-2,0\}$ joins two vertices of one path that are not neighbours, so it is not in $B'$. So $t'$ meets $B'$ in two triangles with a common edge; adding it gives a ball again. The same holds for $t''$, which is disjoint from $t'$. Each vertex of $t'$ or $t''$ still lies on a border triangle. (In \cite[Lemma~4.14]{NSW} the balls are used without $t'$ and $t''$.)

\emph{Claim 2. The edges that lie in the inside of $B_k$ are the pairs $ab$, not neighbours on the $m$-circle, with $a+b=4k$ or $4k+1$.}
A pair $ab$ that is not a neighbour pair lies in the squares $(a,b)$, $(a-1,b)$, $(a,b-1)$, $(a-1,b-1)$ (one of them drops out if $a,b$ have distance $2$), with sums $s,s-1,s-1,s-2$, $s=a+b$. All of them are in $B_k$ exactly if $s$ is $4k$ or $4k+1$. An edge $\{a,a+1\}$ lies in squares of several stripes.

\subsection*{\textup{(b)} Cones and exchanges}
Replace every $B_k$ by the cone from a new vertex $w_k$ over its border. A ball is replaced by a ball with the same border, so this is a sphere; $w_k$ is joined to all $m$ old vertices, and exactly the edges of Claim 2 are gone.

Let $(i,j)$ have sum $4k-2$. Put $g=\{i,j\}$, $f=\{i+1,j+1\}$. The two triangles of the square that contain $g$ are border triangles of $B_k$ (the other squares there have sum $4k-3$), and $f$ is an edge of Claim 2. For a square with sum $4k+1$ put $f=\{i,j\}$, $g=\{i+1,j+1\}$; again the triangles containing $g$ are on the border (the other squares there have sum $4k+2$), and $f$ is an edge of Claim 2. Write $f=\{f_0,f_1\}$, $g=\{g_0,g_1\}$. In both cases the two cone tetrahedra $gf_0w_k$ and $gf_1w_k$ have the common triangle $gw_k$, and $f$ is not an edge at the moment. Exchange the two for the three tetrahedra $fg$, $fg_0w_k$, $fg_1w_k$. This keeps a PL sphere. Different squares use different tetrahedra (every border triangle lies in one square of $B_k$) and make different edges $f$, so all exchanges can be done. The map from squares to $f$ reaches every pair of Claim 2 exactly once.

\emph{We leave out the squares that contain both vertices $1$ and $2$.} They are $\{0,1,2,3\}$, the squares $(1,j)$ with $j=5,9,\dots,4n-3$, and those with $j=4,8,\dots,4n-4$: together $2n-1$ squares. So after (b) the missing pairs of old vertices are $\{1,3\}$, $\{2,4i+2\}$ and $\{1,4i\}$, $i=1,\dots,n-1$.

\subsection*{\textup{(c)} A polygon of the new vertices}
The squares at the edge $12$ are $\{0,1,2,3\}$ and $(1,j)$, $j=3,\dots,m-1$. Those of one stripe follow each other around the edge. So after the cones the link of $12$ is the closed path $x_1w_1x_2w_2\dots x_nw_n$ with $x_1=0$ and $x_k=4k-3$ for $k\ge2$. The exchanges of (b) did not touch these tetrahedra. New vertices are not joined to each other so far. For every $k$ exchange the two tetrahedra at the triangle $12x_k$ (their other vertices are $w_{k-1}$, $w_k$) for the three tetrahedra at the new edge $w_{k-1}w_k$. As $n\ge3$, these are $n$ different new edges and different tetrahedra. Now the link of $12$ is the closed path $w_1w_2\dots w_n$. Remove the $n$ tetrahedra at $12$. The rest $D$ is a PL ball with border $\{1,2\}*(w_1\dots w_n)$ (cones from $1$ and from $2$ over the polygon). In $D$ the vertices $1,2$ are not joined, and the only edges among the $w$ are the $w_{k-1}w_k$. As $n\ge4$, the simplices of $D$ with all vertices among $1,2,w_1,\dots,w_n$ are exactly those of the border.

\subsection*{\textup{(d)} Putting in the smaller sphere}
$G$ cuts the link of $x'$ into two discs without inner vertices. Let $H$ be one of them, $yy'$ an edge of $G$, and $T=x'*H$, a ball in $S'$ with $n-3$ tetrahedra. All its vertices and edges lie on its border $H+x'*G$. The path $G^+$ ($G$ with $x'$ put between $y$ and $y'$) is closed, visits all $n$ vertices and cuts the border of $T$ into the discs $H_1=H+x'yy'$ and $H_2=x'*(G\text{ without }yy')$. $S'$ without $T$ is a ball. Add the cones $z*H_1$ and $z'*H_2$ with two new vertices $z$, $z'$. After each addition we have a ball; at the end its border is $\{z,z'\}*G^+$. Call it $D'$.

Now name the vertices of $G^+$ in their cyclic order $w_1,\dots,w_n$, put $z=1$, $z'=2$, and take $S=D+D'$. All common vertices of $D$ and $D'$ are among $1,2,w_1,\dots,w_n$. So by the last sentence of (c) a simplex that is in both lies in the common border. So $S$ is a simplicial complex, two balls glued along their whole border: a PL $3$-sphere. It has $4n+n=5n$ vertices.

\subsection*{\textup{(e)} $S$ is an input for the next step, with $x'=7$}
\emph{Vertex $7$ is joined to all others}, because all missing pairs of old vertices contain $1$ or $2$ and do not contain $7$, and every $w_k$ is joined to every old vertex. \emph{The closed path in its link:} start at $8$, go through $8,9,10,\dots,4n-1,0,1,\dots,6$ and back to $8$, and between $j$ and $j+1$ insert $w_k$, $4k=7+j$, whenever $j\equiv1$ mod $4$. As $j$ runs through $1,5,\dots,4n-3$, each $w_k$ is used once. It remains to see that the following are triangles of $S$. (Exchanges of (b) take away only triangles $gw_k$; (c) and (d) take away only triangles that contain $1$ and $2$.)
\begin{itemize}
\item $\{7,j,j+1\}$, $j\equiv2$ mod $4$, $j\ne6$: it lies in the square $(7,j)$, of sum $1$ mod $4$, which came back in (b).
\item $\{7,j,j+1\}$, $j\equiv3$ mod $4$, $j\ne7$: the squares $(6,j)$, $(7,j)$ have sums $1$ and $2$ mod $4$, so it is a border triangle of stripes.
\item $\{7,j,j+1\}$, $j\equiv0$ mod $4$: it lies in the square $(6,j)$ of sum $2$ mod $4$, which came back.
\item $\{7,j,w_k\}$ and $\{7,j+1,w_k\}$, $j\equiv1$ mod $4$: here $7+j=4k$ and $7+j+1=4k+1$, so both pairs are edges $f$ of stripe $k$, and $fw_k$ is a triangle. (The squares are $(6,j-1)$ and $(7,j+1)$; none contains both $1$ and $2$.) The one exception is the neighbour pair $\{6,7\}$ for $j=5$: $\{4,6,7\}$ lies in $\{4,5,6,7\}$ (sum $10$, stripe $3$) and $\{3,4,6,7\}$ (sum $9$, stripe $2$), so it is on the border of $B_3$, and $\{6,7,w_3\}$ is a triangle.
\item $\{6,7,8\}$: it lies in $\{5,6,7,8\}$ (sum $12$) and $\{6,7,8,9\}$ (sum $14$), so it is a border triangle.
\end{itemize}
So the step can be repeated.

\subsection*{Counts}
\emph{Missing pairs.} All $w_k$ are joined to all old vertices. All edges of $S'$ are kept ($T$ has no inner edge), and the edges of $D$ among the $w$ are edges of $G^+$. So $S$ misses the missing pairs of $S'$ and $2n$ more: $\{1,2\}$, $\{1,3\}$, $\{1,4i\}$, $\{2,4i+2\}$. Adding up over $t$ steps: $2(n_0+5n_0+\dots+5^{t-1}n_0)=(V-n_0)/2$.

\emph{Degree $3$.} There are $2n^2-n$ pairs with $a+b\equiv0$ mod $4$ and $2n^2-2n$ pairs, not neighbours, with $a+b\equiv1$ mod $4$. Without the $2n-1$ omitted ones, $4n^2-5n+1$ pairs $f$ came back in (b), each in exactly three tetrahedra. Such an $f$ lies in no other square of $S$ than its own, and (c), (d) do not touch tetrahedra at it.

\emph{Degree $5$.} Let first $a+b=4k-2$, with $a$, $b$ at distance at least $3$. The link of $ab$ in $C(m,4)$ is the cycle $a+1,b+1,a-1,b-1$. The square $(a,b)$ is in stripe $k$; there $ab$ is the edge $g$, and after the exchange only the tetrahedron $fg$ is at $ab$. The other three squares are in stripe $k-1$. The cone turns their part of the link into $b+1,w_{k-1},a+1$; in the exchanges at $(a-1,b)$ and $(a,b-1)$, one of $a,b$ lies on $f$ and the other on $g$, and each puts one more vertex into the link: $b+1,a-1,w_{k-1},b-1,a+1$. So the degree is $5$.
Now let $a+b=4k-1$, again at distance at least $3$. The squares $(a-1,b)$, $(a,b)$, $(a,b-1)$ are in stripe $k$. The cone turns their part $a-1,b+1,a+1,b-1$ of the link into $a-1,w_k,b-1$, and the exchanges at $(a-1,b)$ and $(a,b-1)$ (of sum $4k-2$) make it $a-1,b+1,w_k,a+1,b-1$. The square $(a-1,b-1)$ is in stripe $k-1$ and has sum $4(k-1)+1$; there $ab$ is the edge $g$, and only $fg$ is at $ab$, which closes the cycle. So the degree is $5$ again.
There are $2n^2-3n$ pairs of the first and $2n^2-2n$ of the second kind. An omitted square changes at most three of them; the tetrahedra changed in (c) contain only such pairs that already belong to omitted squares. So at least $4n^2-5n-3(2n-1)$ pairs have degree $5$.

\emph{Other pairs.} An edge $ab$ of the border of $B_k$ that is not a neighbour pair has $a+b\in\{4k-2,4k-1,4k+2,4k+3\}$. So, except for a bounded number of $a$ for each $k$ (those with one of these $b$ near $a$), $a$ has six neighbours in the border of $B_k$, and $w_ka$ has degree $6$ after the cones. There are four exchanges of stripe $k$ at $a$; two of them raise the degree of $w_ka$ by one (those with $a\in f$) and two lower it (those with $a\in g$). So all but $O(n)$ of the pairs $w_ka$ have degree $6$ before omissions; omissions and (c), (d) change $O(n)$ of them. The $m$ neighbour pairs and the $2n$ pairs of distance $2$ with $a+b\equiv2$ mod $4$ are $O(n)$. In $D'$ only edges of $T$ have another degree than in $S'$, at most $3n-6$.

Together: $E_3(S)=E_3(S')+4n^2+O(n)$ and $\Odd(S)=\Odd(S')+8n^2+O(n)$, and the start has $E_3,\Odd=O(n_0)$. Sum over $n=n_0,5n_0,\dots,5^{t-1}n_0$: the sum of $n^2$ is $(V^2-n_0^2)/24$, the sum of $n$ is $(V-n_0)/4$, and $n_0^2=V^225^{-t}$. This proves the theorem.\qed

\begin{remark}
(a) The count of the pairs $w_ka$ also gives $E_6(S)=E_6(S')+4n^2+O(n)$, so these spheres have $\frac{V^2}6(1-25^{-t})+O(V)$ edges of degree $6$.

(b) From below the counts give $E_3(S)\ge E_3(S')+4n^2-8n$ and $\Odd(S)\ge\Odd(S')+8n^2-19n$, hence $E_3\ge\frac{V^2}6(1-25^{-t})-2V$ and $\Odd\ge\frac{V^2}3(1-25^{-t})-5V$.
\end{remark}

\section{Proof of Theorem~\ref{thm:grid}}\label{app:grid}

$K$ is a closed oriented triangulated $3$-manifold; so $F=E-V$. For vectors in $\R^4$ put $\cov(a,b,c,e;z)=\sign\det(a,b,c,e)$ if $z$ is a combination of $a,b,c,e$ with positive coefficients, and $0$ otherwise. For general position we need here only that the four vectors of every tetrahedron are independent and that $z$ is not in the span of three vectors of a tetrahedron. Then $d=\sum_tq(t)$, where $q(t)$ is $\cov$ of the vectors of $t$ in positive order, at $z$. In particular $|d|\le F$. (In this appendix $q$ is this function, not the number of negative tetrahedra.) We write $x$ for $C_x$ inside $\cov$.

\begin{theorem}[two polygons, {\cite[Theorem~6.1 and Proposition~3.2]{P2}}]\label{thm:twopoly}
Let $a_i$ $(i$ mod $L)$ and $b_j$ $(j$ mod $L')$ be closed polygons, $L,L'\ge3$, given by any vectors of $\R^4$, repetitions allowed. If for every pair $(i,j)$ the five $4\times4$ determinants formed from $a_i,a_{i+1},b_j,b_{j+1},z$ (omit one of the five) are nonzero, then
\[
\Bigl|\sum_{i,j}\cov(a_i,a_{i+1},b_j,b_{j+1};z)\Bigr|\le\frac{LL'}4 .
\]
\end{theorem}
This statement is machine-checked in the form given here.

\subsection*{Flags}
A \emph{flag} is an ordered quadruple $f=(x,x';b,b')$ whose set is a tetrahedron $t(f)$. Each tetrahedron has $24$ flags. The cross edges of $f$ are $xb,xb',x'b,x'b'$. $f$ is \emph{good} if its four cross edges have degree $4$. Goodness depends only on the splitting $\{\{x,x'\},\{b,b'\}\}$ of the tetrahedron; a splitting carries $8$ flags. Let $\cG$ be the set of good flags, $g(t)$ the number of good flags of $t$, $b_t$ the number of edges of $t$ of degree not $4$.
A splitting is good exactly if all edges of $t$ of degree not $4$ lie in its two opposite edges. So $b_t=0$ gives $g=24$; $b_t=1$, or $b_t=2$ with opposite edges, gives $g=8$; all other tetrahedra have $g=0$; call these \emph{bad}. They are the tetrahedra with two edges of degree not $4$ at one vertex. Let $c$ be their number, and $c_0$, $c_1$ the numbers of tetrahedra with $b_t=0,1$. Then $|\cG|=8(F-c)+16c_0\le8F+16c_0$.

\begin{lemma}\label{lem:flags}
On every closed triangulated $3$-manifold (orientable or not) $c\le12\beta$ and $2c_0+c_1\le4V+44\beta$.
\end{lemma}
\begin{proof}
A bad tetrahedron contains two edges $va$, $vb$ of degree not $4$. Then $ab$ is an edge of $\lk(v)$, a triangulated $2$-sphere, joining two of the $\beta_v$ vertices $u$ of $\lk(v)$ with $\deg(uv)\ne4$. A simple planar graph on $\beta_v$ vertices has at most $3\beta_v$ edges, so there are at most $\sum_v3\beta_v=6\beta$ such triangles $vab$, each in two tetrahedra.
Next, $\sum_e\deg(e)=6F$, so $\sum_tb_t=6F-4(E-\beta)=2F-4V+4\beta$, that is, $\sum_t(2-b_t)=4V-4\beta$. A tetrahedron with $b_t\ge3$ is bad, and $b_t-2\le4$. So $2c_0+c_1=4V-4\beta+\sum_t\max(b_t-2,0)\le4V-4\beta+48\beta$.
\end{proof}

\subsection*{Moves}
For a flag $f=(x_0,x_1;b_0,b_1)$ let $Hf=(x_1,x_2;b_0,b_1)$, where $x_2$ is the vertex opposite $x_0$ across the triangle $x_1b_0b_1$, and $Uf=(x_0,x_1;b_1,b_2)$, where $b_2$ is the vertex opposite $b_0$ across $x_0x_1b_1$. Every triangle is in exactly two tetrahedra, so $H$ and $U$ are defined on all flags and are bijections.

\emph{Commuting.} If $\deg(x_1b_1)=4$, then $UHf=HUf$. The link of $x_1b_1$ is a $4$-cycle; it contains the edges $x_0b_0$ (from $f$), $b_0x_2$ (from $Hf$), $x_0b_2$ (from $Uf$), with $x_0\ne x_2$ and $b_0\ne b_2$. So it is $x_0,b_0,x_2,b_2$. Now $UHf=(x_1,x_2;b_1,y)$ with $y$ the neighbour of $x_2$ on it other than $b_0$, so $y=b_2$; and $HUf=(x_1,y';b_1,b_2)$ with $y'$ the neighbour of $b_2$ other than $x_0$, so $y'=x_2$.

\emph{Orientation.} Let $\epsilon(f)=1$ or $-1$ according as $(x_0,x_1,b_0,b_1)$ is positively ordered in $K$ or not. The two tetrahedra at a triangle induce opposite orientations on it, so $(x_2,x_1,b_0,b_1)$ has the sign $-\epsilon(f)$, and $(x_1,x_2,b_0,b_1)$ has the sign $\epsilon(f)$. In the same way for $U$. So $\epsilon(Hf)=\epsilon(Uf)=\epsilon(f)$.

\subsection*{Rectangles}
Let $m\ge1$. $f$ is \emph{full} if $U^jH^if$ is good for all $0\le i,j<m$; $\Phi\subseteq\cG$ is the set of full flags. Let $f$ be full. Define $x_i$ by $H^if=(x_i,x_{i+1};b_0,b_1)$, $0\le i<m$, and $b_j$ by $U^jf=(x_0,x_1;b_j,b_{j+1})$, $0\le j<m$. Then
\[
U^jH^if=(x_i,x_{i+1};b_j,b_{j+1})\qquad(0\le i,j<m).
\]
First, $HU^jH^if=U^jH^{i+1}f$ for $i+1<m$: pull $H$ through one $U$ at a time; each exchange is made at a flag $U^kH^if$ with $k<j$, which is good. Now $U$ does not change the first pair, so the first pair of $U^jH^if$ is $(x_i,x_{i+1})$; $H$ does not change the second pair, so the second pair of $U^jH^if=H^iU^jf$ is $(b_j,b_{j+1})$. Repetitions among the $x_i$ or among the $b_j$ are allowed.

\begin{lemma}\label{lem:rect}
For full $f$ let $S(f)=\sum_{0\le i,j<m}\cov(x_i,x_{i+1},b_j,b_{j+1};z)$. Then $|S(f)|\le\frac14m^2+5m+5$.
\end{lemma}
\begin{proof}
Take vectors $w,w'$ and the closed polygons $(x_0,\dots,x_m,w)$ and $(b_0,\dots,b_m,w')$, each with $m+2\ge3$ edges. Of the $(m+2)^2$ pairs of edges, $m^2$ give $S(f)$; the other $4m+4$ contribute at most $1$ each in absolute value. So Theorem~\ref{thm:twopoly} gives $|S(f)|\le\frac14(m+2)^2+4m+4$ if the determinants are nonzero for suitable $w,w'$. The quadruples of two genuine edges are tetrahedra of $K$. Every other quadruple consists of $w$ or $w'$ or both and of vertices of $K$ that lie in one tetrahedron. A determinant that contains $w$ or $w'$ has as its other entries vectors of one tetrahedron, possibly together with $z$; these are linearly independent because $z$ is outside the span of any three vectors of a tetrahedron. So the determinant is not identically zero as a polynomial in $(w,w')$. A determinant without $w$ and $w'$ occurs only when the single added vector of the quadruple is the omitted one; it is the determinant of $z$ and three vectors of a tetrahedron, which is nonzero. So almost every $(w,w')$ works.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:grid}\textup{(i)}]
Since $|d|\le F$, let $m\ge9$; for $m\le8$ we have $\frac14+\frac6m\ge1$.
As $\cov$ changes its sign under odd permutations, $\epsilon(h)\cov(h;z)=q(t(h))$ for a flag $h$; write $q(h)=q(t(h))$. For $f\in\Phi$ we have $\epsilon(f)S(f)=\sum_{i,j}q(U^jH^if)$. For fixed $(i,j)$ the map $U^jH^i$ is injective and maps $\Phi$ into $\cG$, so its image misses exactly $|\cG|-|\Phi|$ elements of $\cG$. Average over the $m^2$ pairs $(i,j)$:
\begin{equation}\label{eq:g1}
\Bigl|\sum_{h\in\cG}q(h)\Bigr|\le|\Phi|\Bigl(\frac14+\frac5m+\frac5{m^2}\Bigr)+|\cG|-|\Phi| .
\end{equation}
Moreover
\begin{equation}\label{eq:g2}
\Bigl|8d-\sum_{h\in\cG}q(h)\Bigr|\le\sum_t|8-g(t)|=8c+16c_0 .
\end{equation}

\emph{Good flags that are not full.} Let $N$ be the number of flags $h\notin\cG$ with $H^{-1}h\in\cG$ or $U^{-1}h\in\cG$. Let $f$ be good and not full. If some $H^if$, $0<i<m$, is not good, take the least such $i$ and $h=H^if$. Otherwise all $H^if$ are good, and for some $i$ there is a least $j\in[1,m-1]$ with $h=U^jH^if$ not good. In both cases $h$ is counted in $N$, and $(i,j,h)$ determines $f$. So
\begin{equation}\label{eq:g3}
|\cG|-|\Phi|\le m^2N .
\end{equation}
If $t(h)$ is bad there are $24$ flags $h$ for each tetrahedron. Otherwise let $h=(x_1,x_2;b_0,b_1)$ with $H^{-1}h=(x_0,x_1;b_0,b_1)$ good. Then $x_1b_0,x_1b_1$ have degree $4$, so one of $x_2b_0,x_2b_1$ has not; its opposite edge in $t(h)$ is $x_1b_1$ or $x_1b_0$, of degree $4$. Since $t(h)$ is not bad, its edges of degree not $4$ lie in one opposite pair, so $b_{t(h)}=1$. For $U$ the same with the roles exchanged. A tetrahedron with $b_t=1$ has $16$ flags that are not good. So $N\le24c+16c_1$.

\emph{Conclusion.} For $m\ge9$, $5/m+5/m^2\le6/m$, and the bracket in \eqref{eq:g1} is below $0.87$. With $c\le12\beta$, $c_0\le2V+22\beta$, $c_1\le4V+44\beta$,
\begin{align*}
8|d|&\le(8F+16c_0)\Bigl(\frac14+\frac5m+\frac5{m^2}\Bigr)+m^2(24c+16c_1)+8c+16c_0\\
&\le2F+\frac{48F}m+30(2V+22\beta)+m^2(64V+992\beta)+96\beta .
\end{align*}
So $|d|\le\frac F4+\frac{6F}m+m^2(8V+124\beta)+7.5V+94.5\beta\le\frac F4+\frac{6F}m+9m^2V+126m^2\beta$, since $m^2\ge81$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:grid}\textup{(ii)}]
Now squares of different sizes are used. A flag $f$ is \emph{$k$-full} if the square $Q_k(f)=\{U^jH^if:0\le i,j<2^k\}$ lies in $\cG$. Then $H$ and $U$ commute inside the square, and by Lemma~\ref{lem:rect} with $m=2^k$, $|\sum_{Q_k(f)}q|\le\frac144^k+5\cdot2^k+5\le\frac144^k+10\cdot2^k$.

Fix $\ell\ge1$ and put $\mu=2^\ell$. For $h\in\cG$ and an \emph{address} $(i,j)\in[0,\mu)^2$ with binary digits $i_r,j_r$ put $f^0=h$, $f^{r+1}=U^{-2^rj_r}H^{-2^ri_r}f^r$, and let $k(h,i,j)$ be the largest $k\le\ell$ for which $f^k$ is $k$-full. ($f^0$ is $0$-full; smaller squares on the way need not be full.)

\emph{Decomposition.} If $f=f^k$ is $k$-full, then $h$ is the member of $Q_k(f)$ with position $(i\bmod2^k,\,j\bmod2^k)$, because the way from $f$ to $h$ stays inside the square, where $H$ and $U$ commute. Conversely, fix a $k$-full $f$ and the digits from place $k$ on such that no later $f^r$ is $r$-full. Each of the $4^k$ positions gives one $h$ in $Q_k(f)$, which lies in $\cG$, with $f^k=f$ and the same later $f^r$. So $\cG\times[0,\mu)^2$ is a disjoint union of complete squares, each used once at every position. With $n_k=\mu^{-2}\,\#\{(h,i,j):k(h,i,j)=k\}$,
\[
\Bigl|\sum_{h\in\cG}q(h)\Bigr|\le\sum_kn_k\Bigl(\frac14+10\cdot2^{-k}\Bigr)=\frac{|\cG|}4+10\sum_k2^{-k}n_k .
\]

\emph{Bound for $n_k$, $k<\ell$.} Now $f^{k+1}$ is not $(k+1)$-full, and for a fixed address $h\mapsto f^{k+1}$ is injective. If $f^{k+1}\in\cG$, it is one of at most $4^{k+1}N$ flags, by \eqref{eq:g3} with $m=2^{k+1}$. Otherwise the way back from $h$, fewer than $2^{k+2}$ single steps in an order fixed by the address, has a first flag $h'\notin\cG$; then $Hh'$ or $Uh'$ is in $\cG$. The address, the number of the step and $h'$ determine $h$: at most $2^{k+2}N'$ cases, $N'$ the number of such $h'$. As above, $N$ and $N'$ are at most $N^*=24c+16c_1$. So $n_k\le\min(|\cG|,\,8\cdot4^kN^*)$, and $n_\ell\le|\cG|$. If $N^*=0$, all $n_k$ with $k<\ell$ vanish. Otherwise let $y=(|\cG|/8N^*)^{1/2}$: the terms $2^{-k}n_k$ with $2^k\le y$ add up to less than $16N^*y$, those with $2^k>y$ also. So for $\ell\to\infty$
\[
\Bigl|\sum_{h\in\cG}q(h)\Bigr|\le\frac{|\cG|}4+40\sqrt{8N^*|\cG|} .
\]

\emph{End.} With \eqref{eq:g2} and $|\cG|\le8F+16c_0$,
\[
|d|\le\frac F4+5\sqrt{8N^*|\cG|}+\frac18(20c_0+8c),
\]
and $c_0\le2V+22\beta$, $N^*\le64V+992\beta\le992(V+\beta)$. If $V+\beta\ge F/1680^2$, the claim follows from $|d|\le F$. Otherwise $|\cG|\le8F+352(V+\beta)\le8.0002\,F$, the root term is at most $5(8\cdot992\cdot8.0002)^{1/2}(F(V+\beta))^{1/2}<1259.9\,(F(V+\beta))^{1/2}$, and the rest is at most $5V+67\beta\le67(V+\beta)\le0.04\,(F(V+\beta))^{1/2}$.
\end{proof}

\section{Proof of Proposition~\ref{prop:gale}}\label{app:gale}

\subsection*{Definition}
In dimension $4$ with $V$ vertices the dual vectors have rank $r=V-5$. One starts with $e_1,\dots,e_r,-(e_1+\dots+e_r)$ and makes two double extensions
\[
p=[a_1^{s_1},\dots,a_r^{s_r}],\qquad q=[p^-,a_1^-,\dots,a_{r-1}^-],
\]
with different $a_1,\dots,a_r$ among the vectors present and signs $s_i$. Here $[a_1^{s_1},\dots,a_r^{s_r}]$ stands for the vector $s_1a_1+\tau s_2a_2+\dots+\tau^{r-1}s_ra_r$ with $\tau>0$ small enough. The polytopes dual to such configurations are the Gale-sewn ones; they are simplicial and neighbourly, and their combinatorial types do not depend on the coordinates \cite{Pad}.

After the first double extension the dual is a convex polygon $Y_0$ with $N=V-2$ vertices. The second one is given by an order $a_1,\dots,a_r$ of all but three vertices of $Y_0$ and signs. Call $a_i$ \emph{low} if $s_i=+$, \emph{high} if $s_i=-$. Let $Y_i$ be the polygon $Y_0$ without $a_1,\dots,a_i$; $Y_r$ is a triangle. Triangulations $\cL(Y_i)$, $\cU(Y_i)$ are defined as follows: $\cL(Y_r)=\cU(Y_r)=\{Y_r\}$. For $i<r$: if $a_{i+1}$ is low, $\cL(Y_i)$ consists of all triangles $a_{i+1}xy$, $xy$ a side of $Y_i$ not at $a_{i+1}$, and $\cU(Y_i)=\cU(Y_{i+1})$ plus the triangle of $a_{i+1}$ and its two neighbours in $Y_i$. If $a_{i+1}$ is high, exchange $\cL$ and $\cU$.

\begin{lemma}\label{lem:list}
The tetrahedra of the Gale-sewn polytope are: $pq*(\text{sides of }Y_0)$; $q*\cL(Y_0)$; $p*\cU(Y_0)$; and for $i=1,\dots,r$: $a_i*\cL(Y_i)$ if $a_i$ is low, $a_i*\cU(Y_i)$ if $a_i$ is high.
\end{lemma}
(This spells out in dimension $4$ the description by lexicographic triangulations in \cite[Section~4.1]{Pad}.)
\begin{proof}
Let $x_j$ in the plane be the vertices of $Y_0$. With $\delta>0$ small and then $\epsilon>0$ small (depending on $\delta$) put in $\R^5$
\[
\text{vertex }j:\ (1,x_j,h_j,g_j),\qquad p:\ (0,0,1,1),\qquad q:\ (0,0,0,1),
\]
where $h(a_i)=-s_i\delta^{i-1}$ for $i\le r$, $g(a_i)=\epsilon^i$ for $i\le r-1$, and $h=g=0$ otherwise. The five rows of coordinates are orthogonal to the dual configuration: the first three because $Y_0$ is dual to the vectors before the second extension, the last two because $\sum h_ja_j+p=0$ and $\sum g_ja_j+p+q=0$ are the definitions of $p$ and $q$. They have rank $5$, so these vectors span the cone over the polytope.

\emph{Facets with $q$} are $q*(\text{facets of the cone }Z\text{ of the vectors }(1,x_j,h_j)\text{ and }p=(0,0,1))$. In the same way $Z$ has the facets $p*(\text{sides of }Y_0)$ and the lower side of the polygon with heights $h$. As $|h(a_1)|\gg|h(a_2)|\gg\cdots$, the lower side is $\cL(Y_0)$ and the upper side is $\cU(Y_0)$, by induction: a very low vertex of a convex polygon is joined to all sides that do not contain it; from above one sees the picture of the remaining vertices and one more triangle, that of the low vertex and its two neighbours.

\emph{Facets without $q$} form the lower side for the last coordinate. Because $g(p)\gg g(a_1)\gg g(a_2)\gg\dots\ge0$, this is the placing triangulation in the order: first the four vertices $a_r$ and $Y_r$ (one tetrahedron $a_r*Y_r$), then $a_{r-1},\dots,a_1,p$, each new vertex joined to the facets it sees. When $a_i$ is placed, the vertices present are those of $Y_i$, with heights of order $\delta^i$ or less, and $a_i$ lies outside the polygon $Y_i$ with height $-s_i\delta^{i-1}$. So it lies below the planes of all facets if it is low, and above all of them if it is high: it sees exactly $\cL(Y_i)$, or exactly $\cU(Y_i)$. $p=(0,0,1)$ sees exactly the upper facets $\cU(Y_0)$.
\end{proof}
The number of these tetrahedra is $N+2(N-2)+\sum_{i=1}^r(N-i-2)=V(V-3)/2$, as it must be. Exchanging $p$ and $q$ and reversing all signs exchanges $\cL$ and $\cU$ and leaves the list unchanged.

\begin{proof}[Proof of Proposition~\ref{prop:gale}]
We show, by induction on $V$, for all lists of Lemma~\ref{lem:list} (any polygon, order and signs) that the complex arises from the boundary of the $4$-simplex by sewing steps. $V=5$ is the simplex. Let $V\ge6$, so $r\ge1$. By the symmetry just mentioned we may assume that $a_1$ is low. Let $u,v$ be the neighbours of $a_1$ in $Y_0$ and $\Pi$ the path of sides of $Y_1$ other than $uv$. Then the sides of $Y_0$ are $\Pi$, $a_1u$, $a_1v$; $\cL(Y_0)=a_1*\Pi$; and $\cU(Y_0)=\cU(Y_1)+a_1uv$. So $K$ has the tetrahedra
\[
pq*\Pi,\quad pqa_1u,\quad pqa_1v,\quad qa_1*\Pi,\quad pa_1uv,\quad p*\cU(Y_1),\quad a_1*\cL(Y_1),
\]
and the rest $R$ given by $a_2,\dots,a_r$.

Let $K'$ be the complex with $V-1$ vertices given by the polygon $Y_1$, the order $a_2,\dots,a_r$ with all signs reversed, $a_1$ in the place of $p$ and $p$ in the place of $q$. (For $V=6$ it is the boundary of the simplex.) Reversing signs exchanges $\cL$ and $\cU$, so $K'$ has the tetrahedra
\[
a_1p*\Pi,\quad a_1puv,\quad p*\cU(Y_1),\quad a_1*\cL(Y_1),
\]
and the same rest $R$. In $K'$ the edge $a_1p$ lies in $V-3=(V-1)-2$ tetrahedra, so it is universal, and $K$ arises from $K'$ by removing $a_1p*\Pi$ and adding
\[
q*\{pww',\ a_1ww'\ (ww'\text{ in }\Pi),\ pa_1u,\ pa_1v\}=q*\bd(a_1p*\Pi).
\]
This is a sewing step at the edge $a_1p$ of $K'$ with the kept tetrahedron $a_1puv$ and the new vertex $q$. By induction $K'$ arises from the simplex by sewing steps, so $K$ does.
\end{proof}

\section{Provenance and checks}\label{app:prov}

All statements and proofs were found and written by AI (Claude, Anthropic); the author directed the work and decided what to publish. ``Reader'' means a separate AI session, not the one that found the statement, that worked through the proof and derived it again. \textbf{No human has checked the proofs, and no human has checked the definitions of the Lean files.} Table~\ref{tab:prov} lists who read what. (The proofs of \eqref{T} and of Proposition~\ref{prop:best} printed here are shorter than the first ones. They were found while the statements were put into Lean, and one reader has read them.) In addition, the session that wrote the first version of this text went through every proof again while writing it down; this is not counted in the table. One further reader read the present text as a whole, derived the proofs in Section~\ref{sec:below} again, and found no wrong theorem; its corrections are worked in.

Many of the results, with other proofs or longer versions, and most of the reports of the readers are public \cite[folders \texttt{n4-one-sixth-all-shapes}, \texttt{n4-all-edges-below-one-sixth}, \texttt{n4-smaller-theorems} and \texttt{reviews-addenda-50-55}]{Rep}.

\begin{table}[ht]\centering\small
\begin{tabular}{p{0.33\textwidth}p{0.33\textwidth}p{0.23\textwidth}}\toprule
Statement & Read by & In Lean\\\midrule
Theorem~\ref{thm:sixth}, Prop.~\ref{prop:rows}~\eqref{S} & 2 readers & yes\\
Theorem~\ref{thm:main}, \eqref{b7}, \eqref{b8}, Prop.~\ref{prop:rows}, Lemmas~\ref{lem:I3M} to \ref{lem:four}, Cor.~\ref{cor:near} & 1 reader & yes, the lemmas in the form needed (Cor.~\ref{cor:near} without $\min(p,q)$, $E_6$)\\
\eqref{b9}, Props.~\ref{prop:small}, \ref{prop:best}, \ref{prop:closed} (added by that reader) & 1 further reader & yes\\
Section~\ref{sec:sixes} & 1 reader & only \eqref{b12} and \eqref{Fc} for $M=0$\\
Prop.~\ref{prop:ids}, Remark~\ref{rem:kX} & 2 readers & no (a summed form of (I1) occurs)\\
Prop.~\ref{prop:33} (corrected by a reader) & 1 further reader & only $E_3\le V^2/3-V$ for $M=0$\\
Section~\ref{sub:oneless}, Prop.~\ref{prop:exact} & 2 readers; the proof of Cor.~\ref{cor:odd}(i), written while drafting, 1 reader & only \eqref{eq:exact} for $M=0$\\
Remark~\ref{rem:onereader} & 2 readers & no\\
Theorem~\ref{thm:spheres} & 1 reader; the proof of step (e), the short proof of Claim 1 and the constants $2V$, $5V$ were written by that reader, and these and the counts of degree $5$ and $6$ written while drafting were read by one further reader & no\\
Theorem~\ref{thm:below} (outline in Section~\ref{sec:below}; full text and programs in \cite{Rep}) & 1 reader for the proof with these numbers (one identity was only tested by it and derived by others), 2 more for the same proof with an earlier set of numbers (1 of them for the part by hand); see Section~\ref{sec:below} for the programs & yes, for $V\ge7$, in general position\\
Prop.~\ref{prop:price} & 2 readers & yes, as part of Theorem~\ref{thm:below}\\
Cor.~\ref{cor:few} & found by a reader, 2 further readers & no\\
Theorem~\ref{thm:beta}, Remark~\ref{rem:beta}, Prop.~\ref{prop:gale}, Theorems~\ref{thm:grid}(ii), \ref{thm:sewn}, Prop.~\ref{prop:edgedisj} & 1 reader & no\\
Theorem~\ref{thm:grid}(i), Lemmas~\ref{lem:lowtri}, \ref{lem:flags}, Theorem~\ref{thm:cond} & 1 reader, and a second pass in an audit & yes, for finite sets of tetrahedra in which every triangle lies in exactly two tetrahedra and all vertex links are planar; Theorem~\ref{thm:cond} in the form of Section~\ref{sec:cond}\\
Theorem~\ref{thm:twopoly} & see \cite[Appendix~B]{P2} & yes\\\bottomrule
\end{tabular}
\medskip
\caption{Who read what. All readers are AI sessions.}
\label{tab:prov}
\end{table}

\subsection*{Repairs}
No reader found a wrong statement among those printed here; an earlier version of Proposition~\ref{prop:33} lacked the condition that all edges are present and was false. For Theorem~\ref{thm:below} a first list of patterns for the weaker constant $1.4\cdot10^{-14}$ was wrong and was replaced; the history is in \cite{Rep}. The proof of Lemma~\ref{lem:eight} lacked a case (a tetrahedron of $W$ with a vertex outside the hexagon), which a reader added. In step (e) of Appendix~\ref{app:spheres} the triangles had first been checked only by computer, for $n\le28$; a reader supplied the proof. While this paper was written, one wrong reason was found in the count of the edges of degree $5$ in Appendix~\ref{app:spheres} (a reflection that does not preserve the stripes); it is replaced by a direct count, which was also confirmed by a small program for $n=5,7,12$ and has since been read by one further session. A later reader of Remark~\ref{rem:onereader} added the cases $V=5,6$ of (b) and an explicit orientation rule for faces; neither changes the statements as printed here.

\subsection*{Exact tests}
All tests used whole numbers only. Tests are evidence for correct bookkeeping, not a proof, and they do not show how close the bounds are.

For Sections~\ref{sec:hole} to \ref{sec:proof} two programs were written separately. The reader's program checked the relations and all bounds, each as a separate test, on $15{,}086$ polytopes: all $431$ and $13{,}935$ neighbourly polytopes with $10$ and $11$ vertices in the coordinates of Firsching's list \cite{Fir}, $375$ random and $320$ stacked polytopes with $7$ to $14$ vertices, cyclic polytopes with $7$ to $21$ vertices, and $10$ polytopes with $12$ to $24$ vertices that carry maps of large degree; together $779{,}146$ maps and no failure. A program with one deliberately wrong sign reports failures at once.

For Section~\ref{sec:sixes} and Proposition~\ref{prop:ids} a reader's program checked $22{,}336$ polytopes, about $7{,}800$ of them with missing edges, and $191{,}382$ maps, without failure; for Section~\ref{sub:oneless} it checked $13{,}046$ polytopes, $48{,}003$ maps and $240{,}015$ pairs of a map and a triangulation, without failure.

The spheres of Theorem~\ref{thm:spheres} were built, by a program written from the text of the proof, for $n_0=5,\dots,13,17,20$ with $t=1$, for $n_0=5,\dots,8$ with $t=2$, and for $n_0=5$, $t=3$. Every triangle lies in two tetrahedra and all links are right; and each complex was proved to be a sphere, by shrinking the complement of a tetrahedron to a point or by reducing the complex to the boundary of a $4$-simplex with bistellar exchanges and edge contractions.

\subsection*{Literature}
The searches covered arXiv, OpenAlex and the general web in December 2026, not MathSciNet and zbMATH. For the price formula (Proposition~\ref{prop:price}) and for the exact identities of Section~\ref{sec:identities}, beyond the comparison with \cite{HM}, no separate search was made. ``We found no earlier statement'' means no more than that.

\subsection*{Acknowledgement}
The results were found with the help of AI systems (Claude, by Anthropic), and every review and check mentioned in this paper was made by AI agents. The author thanks F.~Bihan for posing the question.

\end{document}